%% file: sampling.tex
\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=25mm,bottom=26mm]{geometry}
\usepackage{xcolor,needspace,booktabs}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Bilinear sums in arbitrary residue classes beyond the square-root level},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}

\newcommand{\F}{\mathbb F}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\subsect}[1]{\par\Needspace{3.5\baselineskip}\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{\detokenize{#1}}}}
\newcommand{\abs}[1]{\left|#1\right|}

\newcommand{\E}{\mathbb E}
\newcommand{\ov}{\overline}
\newcommand{\vp}{\varphi}

\newcommand{\cL}{\mathcal L}
\newcommand{\cI}{\mathcal I}
\newcommand{\cC}{\mathcal C}
\newcommand{\cR}{\mathcal R}

\newcommand{\e}{\mathrm e}

\newcommand{\cond}{\operatorname{cond}}
\newcommand{\ia}[2]{\langle #1,#2\rangle}
\newcommand{\ls}{\mathrel{\ll_*}}
\newcommand{\bbP}{\mathbb P}
\newcommand{\unit}{(\Z/q\Z)^\times}

\makeatletter
\renewcommand*\l@section{\vskip2.8pt\@dottedtocline{1}{0pt}{1.8em}}
\makeatother
\begin{document}
\begin{center}
{\LARGE\bfseries Bilinear sums in arbitrary residue classes\\[3pt]
beyond the square-root level\par}
\vspace{11pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}
\begin{abstract}
Let $MN=X$, with $M=X^{1/2-1/299}$ and $N=X^{1/2+1/299}$.
We prove a level of distribution of $1/2+1/900$ for products
of two primes of sizes $M$ and $N$. We sum the maximum
absolute error over reduced classes for every modulus up
to this level, with any fixed logarithmic saving. The result
allows an arbitrary divisor-bounded weight on the shorter
variable, chosen separately for each modulus and class.

More generally, put $J=N/Q$ and $H=Q/M$. Given a unit
$a_q$ modulo each $q\in(Q,2Q]$, we sample the progressions
$n\equiv a_q/m\bmod q$ over $M<m\le 2M$ coprime to $q$.
For any sequence bounded by one on $(N,2N]$, we subtract
the contribution of characters of conductor at most $J$
from each sum and divide by $J$. The mean square over $q,m$
is $\ll (H/J^2)^{1/3}N^{o(1)}$ for
$1\le J\le N^{1/225}$ and $1\le H\le J^2$.
We split the sequence into two parts, then minimize
a penalty on the local variance of one part as measured
on the other. The Weil bound over prime fields controls
the resulting averages on the sampled progressions.
With three parts and a spectral projection, we obtain
$\ll (H/J^3)^{1/7}N^{o(1)}$ for
$1\le J\le N^{1/1473}$ and $1\le H\le J^3$.
\end{abstract}
\tableofcontents
\clearpage
\input{results}
\input{context}
\input{plan}
\input{measures}
\input{inverse}
\input{transfer}
\input{regularize}
\input{dual}
\input{costs}
\input{colors}
\input{spectral}
\input{complete}
\input{primes}
\input{descent}
\input{notes}
\input{references}
\end{document}

%% file: results.tex
\section{How many of the sampled progressions can have a large error?}
\label{sec:main}

Suppose we want to count pairs of primes $p\sim M$, $l\sim N$
with $pl\equiv a\bmod q$, where $a$ is a unit. Here and below
$k\sim K$ means $K<k\le2K$. For each $p$ coprime to $q$
we have to count primes $l$ in the progression $a/p\bmod q$.
If $M<q<N$, only a small fraction of the progressions may
have been selected. Can one choose $a$ to pick out a set
on which the prime number theorem in arithmetic progressions
performs poorly?

We prove the following estimate, with the absolute value
taken before summing even over the short factor. Write
$\pi(I)$ for the number of primes in the interval $I$ and
$\pi(I;q,y)$ for the number in the class $y\bmod q$.
A star on a maximum restricts the classes to units.
Unless specified otherwise, interval suprema are over
subintervals of
$\cI=(N,2N]$.

\begin{thm}\label{th:primes}
Let $X$ tend to infinity and put
\[
  M=X^{1/2-\beta},\qquad N=X^{1/2+\beta}.
\]
Suppose the fixed real numbers $\theta,\beta$ satisfy
either line of
\begin{equation}\label{eq:range}
 \begin{array}{lll}
  \mathrm{(i)} &0<3\theta<\beta,&224\beta+222\theta<1,\\
  \mathrm{(ii)}&0<2\theta<\beta,&1472\beta+1469\theta<3/2.
 \end{array}
\end{equation}
Then for every $B>0$ we have
\begin{equation}\label{eq:prime}
 \sum_{q\le X^{1/2+\theta}}\max_{a\bmod q}^{*}
    \sum_{\substack{m\sim M\\(m,q)=1}}
       \sup_I\abs{\pi(I;q,a/m)-\frac{\pi(I)}{\vp(q)}}
                  \ll_{\beta,\theta,B} \frac{X}{(\log X)^B}.
\end{equation}
\end{thm}

In particular we may take $\beta=1/299$ and $\theta=1/900$.
Restrict $m$ to primes and take $I$ to be the intersection
of $\cI$ with $(0,x/m]$, for a cutoff $x$ which can depend
on $q,a$. This gives the same estimate for the sum of the
maximum errors in counting products $pl\le x$ in a reduced
class, with main term
\[
 \frac{1}{\vp(q)}
  \#\{p\sim M,\ l\sim N:\ p,l\text{ prime},\ pl\le x,\ (pl,q)=1\}.
\]
Indeed $q<N$ for large $X$, and the two prime intervals
are disjoint. The same choice of intervals with the
absolute values retained in \eqref{eq:prime} controls the
errors for every subset of the primes $p$.

The example uses a narrow range of unequal lengths.
Line~(i) admits a $\beta$ for each $0<\theta<1/894$.
Line~(ii) permits $0<\theta<1/2942$ and allows the two
factors to be closer at a given $\theta$. For instance,
take
$\beta=1/1800$ and $\theta=1/4000$. Then $\beta$
lies strictly between $2\theta$ and $3\theta$.
In both lines one factor is longer than the largest
modulus by a power of $X$. The theorem leaves open the case
of two primes of order $\sqrt X$ for moduli above $\sqrt X$,
and does not estimate the error for individual primes of
order $X$ in the Elliott--Halberstam conjecture \cite{EH}.

\subsect{Arbitrary coefficients}
A character of small conductor can have a large mean on many
of our progressions. To allow arbitrary coefficients we first
keep such characters in the main term. For $D\ge1$ define
\begin{equation}\label{eq:delta}
 \Delta_{q,D}(l;a)=
    \ind_{l\equiv a\bmod q}-
    \frac{1}{\vp(q)}
         \sum_{\substack{\chi\bmod q\\ \cond(\chi)\le D}}
           \chi(l)\ov{\chi(a)} .
\end{equation}
We use Dirichlet characters extended by zero off the units.
Thus $\Delta_{q,D}$ vanishes if $(l,q)>1$, and $D=1$ gives
the usual discrepancy on reduced classes. For real
$M,Q,N\ge1$ write
\[
                   J=N/Q,\qquad H=Q/M .
\]
The two cases will use the constants
\[
   (C_2,\gamma_2)=(224,1/3),\qquad
   (C_3,\gamma_3)=(1472,1/7).
\]
The following is our main estimate.

\begin{thm}\label{th:main}
Let $s\in\{2,3\}$. Suppose $N\ge2$ and
\begin{equation}\label{eq:sizes}
        1\le J,\qquad J^{C_s}\le Q,\qquad 1\le H\le J^s .
\end{equation}
Here $\cI$ may be any interval of length $N$, open on
the left and closed on the right, contained in
$(N',2N']$ with $N\le N'\le NJ^2$. Let $A$ be a
complex sequence supported on $\cI$ with $|A|\le1$.
For every $\eps>0$, with $I$ running over subintervals
of this $\cI$,
\begin{equation}\label{eq:main}
 \frac1{QM}\sum_{q\sim Q}\max_{a\bmod q}^{*}
     \sum_{m\sim M}\sup_I
       \abs{\frac1J\sum_{n\in I} A(n)\Delta_{q,J}(mn;a)}^2
       \ll_\eps N^\eps\left(\frac{H}{J^s}\right)^{\gamma_s}.
\end{equation}
\end{thm}

The class can depend on $q$ and the interval on $q,a,m$.
The long sequence $A$ is common to all these choices.
The estimate is uniform in all three lengths. It saves a
power when $H/J^s\le N^{-\eta}$ for fixed $\eta>0$. For
prime $q$ the only character retained is the principal
one. For general $q$ we give the version with a shorter
list of characters below. Note that $Q>\sqrt{MN}$ means
$H>J$. Thus the part $J<H<J^s$ of \eqref{eq:sizes} is of
particular interest. The restriction on $Q$ is equivalent
to $J\le N^{1/(C_s+1)}$.

For $s=2$ we use the large sieve and the Weil bound for
rational functions over prime fields. For $s=3$ we
also use an estimate for sums of Kloosterman fractions
with a maximum over numerators
\cite[Theorem~2.1]{Pouly2026NumeratorsVtwo}. The two
proofs share a comparison of averages, then proceed
separately in Sections~\ref{sec:reg}--\ref{sec:cost}
and Sections~\ref{sec:colors}--\ref{sec:spectral}.
The first and second lines of \eqref{eq:range} follow
from $s=2$ and $s=3$, respectively. Allowing $\cI$
to move lets us cover a longer interval by pieces of
a convenient length before reducing the conductor cutoff.

\subsect{The initial segment of the moduli}
We return to $\cI=(N,2N]$.
Use $\tau$ for the divisor function. For a fixed $K\ge1$,
we consider the condition
\begin{equation}\label{eq:db}
      |A(n)|\le \tau(n)^K(\log(2N))^K\quad(n\in\cI).
\end{equation}
We say $A$ satisfies the Siegel--Walfisz condition if,
for some fixed $K_1\ge0$ and all $B,C>0$, we have
\begin{equation}\label{eq:sw}
 \sup_I\abs{\sum_{\substack{n\in I\\(n,s)=1}}A(n)\chi^*(n)}
   \ll_{B,C} N(\log N)^{-B}\tau(s)^{K_1}
\end{equation}
for every $s\le 2N$ and every nonprincipal primitive character
$\chi^*$ of conductor at most $(\log N)^C$. We view this as
a condition on a family of sequences as $N$ tends to infinity.

\begin{cor}\label{cor:bilinear}
Take $X,M,N,\theta,\beta$ as in Theorem~\ref{th:primes}.
Assume \eqref{eq:db}. For each $q,a$ let $\xi_{q,a}(m)$
be complex numbers with
$\sum_{m\sim M}|\xi_{q,a}(m)|^2\le M(\log(2N))^K$.
For every $B>0$ there is $C=C(B,K)>0$ such that with
$D=(\log N)^C$ we have
\begin{equation}\label{eq:bilinear}
 \sum_{q\le X^{1/2+\theta}}\max_{a\bmod q}^{*}
   \sum_{m\sim M}|\xi_{q,a}(m)|\sup_I
     \abs{\sum_{n\in I} A(n)\Delta_{q,D}(mn;a)}
                   \ll \frac{X}{(\log X)^B}.
\end{equation}
If \eqref{eq:sw} holds we may take $D=1$. The implied
constant can depend on $B,K,\theta,\beta$ and, for this
last assertion, on $K_1$ and the constants in \eqref{eq:sw}.
\end{cor}

This includes any fixed divisor bound on the short sequence,
by increasing $K$. With $A=\ind_{\bbP}$, the indicator of
the primes, the Siegel--Walfisz theorem and partial summation
give \eqref{eq:sw}. The coprimality restriction removes
at most $\log(2N)/\log 2$ primes. The use of Siegel--Walfisz makes the constant in
Theorem~\ref{th:primes} ineffective. Theorem~\ref{th:main}
has no such input.

%% file: context.tex
\section{Comparison with dispersion estimates}\label{sec:context}

There are three separate choices in a bilinear estimate
of this kind. One can choose the moduli, the class for
each modulus and the coefficients on the two variables.
The order of these choices matters even at a single pair
of lengths.

\subsect{A common class}
The dispersion theorem of Fouvry and Radziwi\l\l{}
\cite[Theorem~1]{FRbalance} gives an arbitrary logarithmic
saving with two real divisor-bounded sequences and their
Siegel--Walfisz condition on the sequence of length $N$.
For $X=MN$ the moduli are in a dyadic interval of scale
\[
           N^{56/23} X^{-17/23+\eps}\le Q\le NX^{-\eps}.
\]
Wright \cite[Theorem~2.2]{WrightII} gives the lower
endpoint $N^{34} X^{-17+\eps}$ with the same upper
restriction. Both estimates allow $1\le |a|\le X$,
with $a$ common to the moduli. For example, take
$\beta=1/299$. The upper endpoint allows exponents
approaching $1/2+1/299$ in that problem.
Corollary~\ref{cor:bilinear} gives a smaller range at
these lengths. It permits a separate choice of $a$ and
of the short weight at every modulus. In particular,
partitioning the moduli by the chosen representative
and applying a bound with a logarithmic saving for each
part would lose too much.

For semiprimes with no prescribed sizes of the two
factors, Fouvry and Radziwi\l\l{}
\cite[Corollary~1.4 in the arXiv version]{FRunbalanced}
treat a common class up to $X^{17/33-\eps}$. The case
of two factors there gives an error
$o(X\log\log X/\log X)$, on the scale of the whole
set of semiprimes. A specified pair of dyadic prime
intervals in Theorem~\ref{th:primes} contains only
$\asymp X/(\log X)^2$ pairs.

\subsect{Factorization of the modulus}
For products of two primes, Rakhmonov
\cite[Theorem~1]{RakhmonovProducts} treats a congruence with
right side a given large even integer. His estimate
uses squarefree moduli $qr$ with weights $\lambda_q\nu_r$
and specified ranges of the two factors, and reaches
$6/11-\eps$ at the exponent $5/11$ for the shorter prime.
Theorem~\ref{th:primes} takes the full class maximum over
all moduli, including prime moduli. For the role of
specified divisors in the problem of individual primes,
see Maynard \cite[Theorems~1.1 and 1.2]{May}. The first
estimate there has the full class maximum with a weaker
error term. The second gains arbitrary powers of the
logarithm with a compatibility condition on the classes.

Li \cite[Theorem~1.3]{LiMulti} obtains a Type~II
estimate near equal lengths for a fixed class, with
separate weights on two factors of the modulus and a
restriction on the least prime factor on one side of
the convolution. For a result with two divisor-bounded
coefficients and arbitrary classes over smooth moduli
see \cite[Theorem~1.1]{Pouly2026Fibres}.

\subsect{The weight on the short variable}
In \cite[Theorem~1.1]{Pouly2026NumeratorsVtwo} the variables
can both have size $\sqrt X$, the class can vary freely,
and the sum runs up to $X^{35/69-\eps}$. The first
variable there runs over an interval with weight one.
The weighted extension in
\cite[Theorem~12.1]{Pouly2026NumeratorsVtwo}
uses a bound for the cost of writing this weight as a
superposition of additive phases. The elementary cost
for a sequence bounded by one can be of order $\sqrt M$,
by Fourier inversion and Cauchy's inequality. Here we
keep the short weight outside the argument by proving a
mean square before introducing it. In exchange, the proof
needs a growing number of representatives of a class among
the long variables for a power saving.

Friedlander, Kurlberg and Shparlinski
\cite[Theorem~1]{FKS} estimate a variance over classes
of the count of products of two primes up to a common
bound. They give versions for both general and prime
moduli. Their square is taken after counting the pairs.
Our square in \eqref{eq:main} is taken before summing
over the short factor and the class maximum is inside
the sum over moduli.

The estimate in \cite[Theorem~1.1]{Pouly2026Residues}
counts products of two primes up to the modulus in every
reduced class for almost all moduli. It allows both
primes to be smaller than the modulus, and the bound for
the exceptions could include all prime moduli. The sum
in \eqref{eq:prime} covers a different pair of lengths,
with a logarithmic saving of any fixed order.

\subsect{Higher uniformity}
An initial approach was to exploit the uniformity of
a convolution on the long variable, motivated by the
bilinear theorem of Pei \cite[Theorem~1.2]{Pei}.
That theorem estimates products of functions on linear
forms when the common step is a product of two separately
weighted variables. Here we apply Cauchy's
inequality to shifts with a single free variable per
group of factors. The function whose Gowers norm has
to be small is an explicit reciprocal phase. The
argument below is independent of Pei's estimates.

%% file: plan.tex
\section{Why a second average is needed}\label{sec:plan}

It helps to see the loss in a direct application of the
large sieve. Take prime moduli for the moment and omit
the interval cutoff. Imagine an array with one row per
modulus and one entry per residue. In row $q$ we record
the sum of $A$ in each class, divided by $J$, minus the
mean over all classes. The large sieve gives a mean square
of order at most $1/J$, up to factors $N^{o(1)}$. If we
keep just $M$ entries of a row of length about $Q$, the
estimate for the new mean square is of order $H/J$.
This reaches one precisely at $Q=\sqrt{MN}$.

For comparison, take $A(n)$ to be independent random
signs. In a class containing $k$ terms of the interval,
the fourth moment of the uncentred sum is $3k^2-2k$.
Indeed, indices in a surviving quadruple are either all
equal or paired in one of three ways. Since $k=O(J)$, the
normalized fourth moment is $O(J^{-2})$. Subtracting the
row mean preserves this upper bound. Even choosing the
entries after seeing the signs would now give a bound
$O(\sqrt H/J)$ for the expected sampled mean square by
Cauchy's inequality. This calculation suggests the range
$H<J^2$. For a deterministic $A$, an unusually large
fourth moment can come from structure in $A$. We have
to use the way the entries are selected.

\subsect{Sampling averages of products}
Selection of a class $y$ is a condition on $a_q/y\bmod q$.
Fourier expansion of the selecting interval therefore
leads to the phase $\e_q(ha_q/y)$, where
$\e(t)=\exp(2\pi i t)$ and $\e_q(t)=\e(t/q)$.
For fixed $q$ no cancellation can be asserted against
an arbitrary bounded function of $y$. Suppose now
the function is an average of products
\begin{equation}\label{eq:example}
        \frac1Q\sum_{r\sim Q} w(r)
                     B_1(y+r)B_2(y-2r)B_3(y+3r).
\end{equation}
All three slopes are nonzero. A shift of $(y,r)$ by
$(v,-v)$ keeps the first argument unchanged, so Cauchy's
inequality can remove $B_1$ while differencing the
reciprocal phase. Three more choices remove $B_2,B_3,w$.
The resulting average of the phase is small by completion
and the Weil bound. Sections~\ref{sec:inverse} and
\ref{sec:transfer} give the argument, including a version
for the square of such an average.

\subsect{Where such averages come from}
Denote the array of centred sums by $TA$, with additional
low frequencies removed for composite moduli.
Taking a fourth moment and applying the adjoint back to
the integers leads to
\[
             \frac1Q\sum_{r\sim Q}|T_r A(n)|^2 T_r A(n)
\]
and a projected term. Each copy of $T_r A(n)$ contains
$A(n)/J$, with no shift at all. The terms in which none
of the three copies uses this point have the form
\eqref{eq:example}, with general slopes, or involve
explicit additive frequencies. A direct estimate for
the terms with the point present loses too much at
integers $n$ lying on many rows with large entries.

A partition of $\cI$ will let us look at the same
sampled sum on disjoint supports. A random affine map
into a prime field gives pairwise independent colours,
so the restriction to one colour, scaled by the reciprocal
of its density, changes $TA$ by little in sampled mean
square. Moreover, the colour itself has a short Fourier
expansion in the sense of the sum of absolute coefficients.
This property will be preserved when we translate a
function as in \eqref{eq:example}.

With two colours we replace the first part of $A$ by
a sequence $F$ chosen to have small local variance.
We measure this variance only at points of the second
colour. Subtracting a diagonal term in the penalty
makes the change in the first part a sum of averages
with nonzero slopes. Hence the comparison applies to
the change. Next we use a mixed moment, with two copies of
$TF$ and two of $Tf$, where $f$ comes from the sampled
adjoint restricted to the second colour. When moving a
copy of $Tf$ across the inner product we can simply
use $F(n)=0$ on this support. The comparison applies
again and bounds the original sampled error.

For three colours we start with the adjoint itself.
The estimate for Kloosterman fractions makes it bounded
after removing a set of small second moment. Each
colour now has small inner product with functions of
the form \eqref{eq:example}, with up to five shifts.
We use this first to control a weighted fourth moment
of two colours. It remains to insert the third twice.
The operator for this last step is Hermitian. Its
part on eigenvalues of large absolute value is precisely
where we can use the comparison once more. This leads
to a sixth moment and accounts for $J^3$ in the second
estimate.

%% file: measures.tex
\section{Two measures on the array}\label{sec:measures}

We assume \eqref{eq:sizes} and use the interval $\cI$
of Theorem~\ref{th:main} until the end of
Section~\ref{sec:complete}. It is enough to take $N$
sufficiently large. We write $B\ls C$ for $B\ll_\eps N^\eps C$
for every $\eps>0$, with nonnegative $C$. All uses of
this notation in the proof involve only a bounded number
of losses of this type. We use, for example,
$\tau(n)\ls 1$ for positive $n\le N^{O(1)}$.

\subsect{Normalizations}
Fix one unit $a_q$ modulo each $q\sim Q$. For a sequence
$g$ supported on $\cI$ and an array $V$ of functions $V_q$
on $\Z/q\Z$, write
\begin{align*}
 \E_{\cI} g&=\frac1N\sum_{n\in\cI}g(n),&
 \E_q b_q&=\frac1Q\sum_{q\sim Q} b_q,\\
 \E_0 V&=\frac1{Q^2}\sum_{q\sim Q}\sum_{y\bmod q}V_q(y),&
 \E_\nu V&=\frac1{QM}\sum_{q\sim Q}
       \sum_{\substack{m\sim M\\(m,q)=1}}V_q(a_q/m).
\end{align*}
These measures have bounded mass. We use the notation
$\E_r$ interchangeably with $\E_q$. Write $\E_{y(q)}$
for the probability average over one row $y\bmod q$.
An array evaluated at an integer is read periodically
in its row. In particular
\begin{equation}\label{eq:density}
 \E_\nu V=\E_0\mu V,\qquad
 \mu_q(y)=H\sum_{\substack{m\sim M\\(m,q)=1}}
                  \ind_{y=a_q/m},\qquad 0\le \mu_q(y)\le H
\end{equation}
since $M\le Q<q$. The norm $\|\cdot\|_2$ and inner product,
linear in the first variable, use $\E_{\cI}$ on sequences
and $\E_0$ on arrays. For functions of $q,n$ we use
$\E_q\E_{\cI}$.

Define
\begin{equation}\label{eq:U}
 U_qg(y)=\frac1J\sum_{\substack{n\in\cI\\n\equiv y\bmod q}}g(n),
 \qquad
 U^*V(n)=\E_q V_q(n).
\end{equation}
Indeed, $N=QJ$ gives $\ia{Ug}{V}=\ia{g}{U^*V}$.
Each class contains at most $J+1$ integers of $\cI$.

\subsect{The frequencies to remove}
Let $\Pi_q$ be the orthogonal projection on the span
of the additive characters of reduced denominator
$d\le J$ modulo $q$, including $d=1$. Put
\[
      \Omega_q g=\Pi_q U_qg,\qquad
      T=(1-\Pi)U,\qquad
      T^*V(n)=\E_q\big(V_q(n)-\Pi_q V_q(n)\big).
\]
Here and below $\Pi$ acts separately on each row.
With $\widehat g(t)=\sum_{n\in\cI}g(n)\e(-nt)$ and
$c_d(x)=\sum_{h\bmod d}^{*}\e(hx/d)$, we have
\begin{equation}\label{eq:omega}
 \Omega_qg(y)=
 \sum_{\substack{d\mid q\\d\le J}}\ \sum_{h\bmod d}^{*}
                \frac{\widehat g(h/d)}{Jq}\e(hy/d)
  =\frac1{Jq}\sum_{n\in\cI}g(n)
                  \sum_{\substack{d\mid q\\d\le J}} c_d(y-n).
\end{equation}
A star in this formula restricts the numerator to be
coprime to the denominator. The choice of $J$ as threshold
will follow from the first calculation in the next lemma.

\begin{lem}\label{lem:basic}
For all sequences $g$ on $\cI$,
\begin{align}
  \|Tg\|_2^2 &\ls J^{-1}\|g\|_2^2,\label{eq:global}\\
  \sum_{d\le J}\sum_{h\bmod d}^{*}
      \frac{|\widehat g(h/d)|}{N} &\ll J\|g\|_2,\label{eq:lone}\\
  \|Tg\|_\infty &\ls \|g\|_\infty,\qquad
  \|T^*V\|_\infty \ls \|V\|_\infty,\label{eq:inf}\\
  \E_\nu |\Omega g|^2 &\ls \|g\|_2^2,\qquad
     \|\E_q\Pi_q(\mu_q V_q)\|_\infty\ls\|V\|_\infty.
                                             \label{eq:variation}
\end{align}
Also $\E_{y(q)}|T_q g(y)|^2\ll\|g\|_2^2$ for every $q$.
\end{lem}

\begin{proof}
By Cauchy in each class,
$\E_{y(q)}|U_qg|^2\ll\|g\|_2^2$, which proves the last
assertion by contraction. By Parseval,
\[
 \|Tg\|_2^2=
 \frac1{Q^2J^2}
   \sum_{q\sim Q}\frac1q
   \sum_{\substack{d\mid q\\ d>J}}\ \sum_{h\bmod d}^{*}
                           |\widehat g(h/d)|^2.
\]
For $d\sim R$ with $J\le R\le 2Q$ the sum of $1/q$
over its multiples is $O(1/R)$. The reduced fractions are
separated modulo one by at least $1/(4R^2)$. The additive
large sieve \cite{MV}, which is invariant under translation
of the interval, bounds this part by
\[
     \ll \frac{N+R^2}{NR}\|g\|_2^2
       \ll \frac1J\|g\|_2^2.
\]
Sum over dyadic $R$. For $d\le J$ the large sieve and
$J^2\le N$ give
\begin{equation}\label{eq:smallLS}
 \sum_{d\le J}\sum_{h\bmod d}^{*}
              |\widehat g(h/d)/N|^2\ll \|g\|_2^2.
\end{equation}
There are $O(J^2)$ terms, proving \eqref{eq:lone}.
We will also use the dual of \eqref{eq:smallLS}, which
bounds the $\|\cdot\|_2^2$ norm on $\cI$ of a sum of
these phases by a constant times the sum of squares of
the coefficients.

Writing $\mu_{\rm M}$ for the M\"obius function, we have
\[
 c_d(u)=\sum_{s\mid (d,u)}s\mu_{\rm M}(d/s),\qquad
             \sum_{u\bmod d}|c_d(u)|\le d\tau(d).
\]
Thus the row
operator $\Pi_q$ has supremum norm at most
$\sum_{d\mid q,d\le J}\tau(d)\ls1$. This proves
\eqref{eq:inf} by \eqref{eq:U}. Finally, for every $n$
and $d\mid q$, $d\le J$, we have
\[
   \sum_{\substack{m\sim M\\(m,q)=1}} |c_d(a_q/m-n)|
             \le (M/d+1)d\tau(d)\ls M .
\]
Indeed we may keep just the coprimality to $d$, for which
inversion permutes the units, and $M\ge Q/J^s\ge J$.
It follows directly from \eqref{eq:omega} that if
$\Omega_qg(y)=\sum_n K_q(y,n)g(n)$, then
\[
  \sum_n|K_q(y,n)|\ls 1,\qquad
  \frac1M\sum_{\substack{m\sim M\\(m,q)=1}}
           |K_q(a_q/m,n)|\ls N^{-1}.
\]
The first bound uses $J+1$ representatives and the
row sum for $\Pi_q$. Cauchy with weights $|K_q(y,n)|$
and the second bound give the first part of
\eqref{eq:variation}. For the other part,
$\Pi_q(\mu_q V_q)(n)$ is a sum on the same $m$ with
coefficients $JH\ov{K_q(a_q/m,n)}$ since $\Pi_q$ is
self-adjoint. Use $JHM=N$.
\end{proof}
\subsect{Removing the point at which the row is read}
For $n\in\cI$ put
\[
 U_r^\circ g(n)=U_rg(n)-g(n)/J,\qquad
 L_rg(n)=T_rg(n)-g(n)/J,\qquad
 d_g(n)=\E_r|L_rg(n)|^2 .
\]
In particular $U_r^\circ g(n)$ counts only other points
of the progression. The map $U_r^\circ$ is self-adjoint
on the integers of $\cI$. The map $L$ takes a sequence
to a function on pairs $(r,n)$.

\begin{lem}\label{lem:point}
For all sequences $g$ on $\cI$,
\begin{equation}\label{eq:point}
 \|\E_r U_r^\circ |g|\|_\infty\ls \E_{\cI}|g|,
 \qquad
 \|d_g\|_\infty\ls\|g\|_2^2,\qquad
 \E_{\cI}d_g\ls J^{-1}\|g\|_2^2 .
\end{equation}
\end{lem}
\begin{proof}
A point $l\ne n$ contributes to the first average at most
$\tau(|n-l|)$ times, with weight $1/(QJ)$. Cauchy in
each class and this bound applied to $|g|^2$ give
$\E_r|U_r^\circ g(n)|^2\ls\|g\|_2^2$ uniformly in $n$.
For the projected part, Cauchy in \eqref{eq:omega} gives
\[
 |\Omega_r g(n)|^2
  \le \tau(r)\sum_{\substack{d\mid r\\d\le J}} d
            \sum_{h\bmod d}^{*}|\widehat g(h/d)/N|^2 .
\]
Averaging in $r$ pays for $d$ by the density of multiples
of $d$, so \eqref{eq:smallLS} applies. This proves the
pointwise bound for $d_g$. For the mean, use
$\E_{\cI}|T_r g(n)|^2\ll \E_{y(r)}|T_r g(y)|^2$ by
counting representatives and then \eqref{eq:global}.
The removed point costs $O(J^{-2}\|g\|_2^2)$.
\end{proof}

%% file: inverse.tex
\section{A reciprocal phase on an interval}\label{sec:inverse}

We now prove the uniformity estimate used in sampling.
For a full prime field, the reciprocal phase is one of
the examples of Fouvry, Kowalski and Michel
\cite[Theorem~1.1, function $\varphi_2$]{FKMGowers}.
Here the modulus can be composite and the norm is taken
on a larger group. We include the calculation to track
collisions at all primes simultaneously.

Choose a prime $200N<P<400N$ and let $G=\Z/P\Z$.
Use probability averages on $G$ and its powers. Write
$\cC$ for complex conjugation. For $k=3,4,6$ the Gowers
norm of a function $K$ on $G$ is given by
\begin{align}
 \|K\|_{U^k(G)}^{2^k}
   &=\E_{x,\mathbf v\in G\times G^k}
        \prod_{\omega\in\{0,1\}^k}\cC^{|\omega|}
                               K(x+\omega\cdot\mathbf v) \notag\\
   &=\E_{\mathbf u\in G^{k-1}}
       \abs{\E_{x\in G}\prod_{\omega\in\{0,1\}^{k-1}}
              \cC^{|\omega|}K(x+\omega\cdot\mathbf u)}^2.
                                                       \label{eq:cube}
\end{align}
In the first line the average is over $x\in G$ and
$\mathbf v\in G^k$. For the second, average in the last
step and the base point, which makes the two base points
independent.

\begin{lem}\label{lem:inverse}
Let $I'\subset[-2N,2N]$ be an interval, $q\sim Q$,
$(a,q)=1$, $0<h<q$, $\xi\in\R$ and
\[
  K_h(n)=\ind_{n\in I'}\ind_{(n,q)=1}
             \e_q(ha/n)\e(\xi n),\qquad
  d=\prod_{\substack{p\parallel q\\p\nmid h}}p .
\]
We set this function to zero when either indicator
vanishes, and use the unique representative in $I'$
when it exists. Division in $\e_q$ is modular. Then
\[
                      \|K_h\|_{U^k(G)}\ls d^{-1/2^k}.
\]
\end{lem}

\begin{proof}
Use the second line of \eqref{eq:cube}. On a nonempty
intersection of the support conditions, each step has
an integer representative of absolute value at most
$4N$. Since $k-1\le5$ and $P>200N$, the sums of
these representatives with $x\in I'$ have no wraparound.
The interval conditions cut out one interval in $x$ and
the real linear phases cancel.

Fix the steps. At a prime $p\mid d$ call a collision
the equality modulo $p$ of two of the $2^{k-1}$ shifts
$\omega\cdot\mathbf u$ with distinct indices. Let $g$
be the product of the primes of collision in $d$.
The remaining summand in $x$ is periodic modulo $q$.
In any complete Fourier coefficient, at a prime
$p\mid d/g$ the Chinese remainder theorem gives the
phase, modulo $p$,
\begin{equation}\label{eq:poles}
    \gamma_p\sum_{\omega\in\{0,1\}^{k-1}}
           \frac{(-1)^{|\omega|}}{x+\omega\cdot\mathbf u}
               +t_p x,\qquad \gamma_p\in\F_p^\times .
\end{equation}
The summation excludes its finite poles. Each pole in
the displayed sum is simple. In particular the rational
function cannot be of the form $R^p-R+c$ over an
algebraic closure, since any pole of such a function
has order divisible by $p$. The Weil bound for rational
functions, in the simple-pole case of
\cite[Lemma~7]{DM}, gives $O(\sqrt p)$ for the local
sum. There are at most $32$ finite poles and at most
a simple pole at infinity. Including or deleting a
regular point at infinity costs at most one.

Use the trivial bound for the other prime powers. The
complete sums are thus $\ls q\sqrt{g/d}$, since a
constant to the power of the number of distinct prime
divisors of $q$ is $\ls1$. Whole periods and completion
of the last partial interval cost a factor
$O(N/q+\log(2q))$. As $q\le2N$, the absolute value
of the inner average in \eqref{eq:cube} is $\ls\sqrt{g/d}$.

For every $\ell\mid d$, the proportion of step tuples
with the above representatives and $\ell\mid g$ is
$\ll 496^{\omega(\ell)}/\ell$, where $\omega(\ell)$
counts distinct prime factors. Indeed each of the
primes contributes at most $\binom{32}{2}=496$ linear
equations to choose from, each with a coefficient $\pm1$.
After the Chinese remainder theorem there are at most
$496^{\omega(\ell)}\ell^{k-2}$ residue tuples modulo
$\ell$, and each has $O((P/\ell)^{k-1})$ lifts since
$\ell\le 2N$. Hence, with zero contribution from
tuples outside the box,
\[
            \E_{\mathbf u}g \ll
                \sum_{\ell\mid d}496^{\omega(\ell)}\ls1
\]
by $g\le\sum_{\ell\mid g}\ell$. Squaring the estimate for
the inner average before summing over the steps yields
$\|K_h\|_{U^k(G)}^{2^k}\ls1/d$, as required.
\end{proof}

%% file: transfer.tex
\section{Sampling products of shifted functions}\label{sec:transfer}

The phase estimate gives a comparison of averages for
the following family of functions. We give both a
supremum norm bound and one in which a few factors are
only measured in mean square. This distinction will affect
the exponent $1/225$.

\subsect{Products with one or two summation variables}
On an interval $I'\subset[-2N,2N]$ take
\begin{equation}\label{eq:test}
 B(n)=\ind_{n\in I'}\e(\xi n)
    \prod_{j=1}^t
      \left(\frac1Q\sum_{r_j\sim Q} w_j(r_j)
         \prod_{i=1}^{l_j} b_{ji}(n+s_{ji}r_j)\right).
\end{equation}
Here $0\le t\le2$, $0\le l_j\le5$, and the nonzero integer
slopes satisfy $|s_{ji}|\le 5J$. We call the expression
in parentheses a block. Translations are included in
the functions $b_{ji}$, which may be arbitrary complex
functions on the integers. Only arguments in $[-12N,12N]$
are used. In this section the two norms of such a function
will be
\[
  B_{ji,\infty}=\sup_{|z|\le12N}|b_{ji}(z)|,\qquad
  B_{ji,2}=\left(\frac1N\sum_{|z|\le12N}|b_{ji}(z)|^2\right)^{1/2}.
\]
All data in \eqref{eq:test} may depend on the outside
modulus $q$ and its selected unit $a$.

Use any $k\in\{3,4,6\}$ for which $l_j\le k-1$
in every block. We can combine factors at the same
slope, taking the product of the functions. The cost
of \eqref{eq:test} is initially
\[
            \prod_j\|w_j\|_\infty
                      \prod_{j,i} B_{ji,\infty}.
\]
For any such $k$, one may pay $B_{j1,2}$ instead of
$B_{j1,\infty}$ in each nonempty block. At the same
time, if $l_1\ge2$ and $s_{11}\ne s_{12}$, one may
also pay $B_{12,2}$ instead of $B_{12,\infty}$. In
this case, if $l_2\ge2$ one may additionally pay
$(B_{22,2}B_{22,\infty})^{1/2}$ instead of
$B_{22,\infty}$. The blocks and their factors
can be ordered as desired before applying this rule.

\begin{lem}\label{lem:sample}
Write $q_2=\prod_{p^e\parallel q,\ e\ge2}p^e$.
For \eqref{eq:test} of cost $C$, any $q\sim Q$ and any
unit $a$ we have, with $M_0=\#\{m\sim M\}$,
\begin{equation}\label{eq:transfer}
 \abs{\frac1{MJ}\sum_{\substack{m\sim M\\(m,q)=1}}
        \ \sum_{n\equiv a/m\bmod q} B(n)
 -\frac{M_0}{MqJ}\sum_{(n,q)=1}B(n)}
       \ls H J^t C\left(\frac{q_2}{q}\right)^{1/2^k}.
\end{equation}
Moreover $\E_q q_2^{1/2^k}\ll1$ for $k=3,4,6$.
\end{lem}

\begin{proof}
First we claim that for $0<h<q$ and $K_h$ of
Lemma~\ref{lem:inverse}, with $I',\xi$ as in
\eqref{eq:test},
\begin{equation}\label{eq:vn}
 \frac1N\abs{\sum_{(n,q)=1} B(n)\e_q(ha/n)}
            \ll J^t C\|K_h\|_{U^k(G)} .
\end{equation}
Regard the functions $b_{ji}$ on $[-12N,12N]$ and $w_j$
on their intervals as functions on $G$, extended by zero.
On the support of $K_h$ and the weights, all arguments
agree with the original integer arguments. Changing to
the probability average on $G^{1+t}$ costs
$(P/N)(P/Q)^t\ll J^t$. Each $L^2(G)$ norm of $b_{ji}$
is at most $B_{ji,2}$.

Write the variables as $(x,r_1,\ldots,r_t)$. For
$1\le i\le k-1$ choose the direction
\[
 v_i=(1,z_{i1},\ldots,z_{it}),\qquad
 z_{ij}=\begin{cases}
              -1/s_{ji}\bmod P&i\le l_j,\\
              0&i>l_j .
           \end{cases}
\]
All slopes used here are invertible. Translation along
$v_i$ leaves the factors of index $i$ in every block
unchanged. Set $v_k=(1,0,\ldots,0)$ to deal with all
the weights $w_j$ at the end.

For clarity, let $X_0$ denote the vector of variables
and $D$ the product to be removed at one step, invariant
under $X_0\mapsto X_0+u v_i$. Let $R$ be the remaining
product. Previous steps, if any, are independent variables
also included in the average. By translation, Cauchy's
inequality and the change to the difference of two steps,
\begin{align*}
 |\E D R|^2
   &\le \E|D|^2\ \E\abs{\E_{u\in G}R(X_0+u v_i)}^2\\
   &= \E|D|^2\ \E_{X_0,\mathrm{previous\ steps},u}
                    R(X_0)\ov{R(X_0+u v_i)}.
\end{align*}
In the last line the previous steps are held the same
in both copies. Each translated factor keeps its invariance
in the direction chosen for it. After $k$ applications the
only remaining average is the cube of $K_h$, since the
first coordinate of every $v_i$ is one. Bounding the
removed functions by their suprema gives \eqref{eq:vn}
with the initial cost. The $2^{i-1}$ copies at step $i$
are paid for once after taking the $2^i$-th root.

For the improved cost, at the first step the arguments
$x+s_{11}r_1$ and, if present, $x+s_{21}r_2$ are
independent uniform elements of $G$. Thus
$(\E|D|^2)^{1/2}$ here costs at most the product of
the corresponding second norms. To use the second
improvement, suppose $l_1\ge2$ and $s_{11}\ne s_{12}$.
At step two the two arguments in the first block are
\[
            x_1,\qquad x_1+(1-s_{12}/s_{11})u_1,
               \qquad x_1=x+s_{12}r_1 .
\]
They are independent and uniform because $u_1$ is uniform
and the two slopes differ modulo $P$. The fourth root
of the product of their two second moments is at most
$B_{12,2}$. If there are factors to remove in the
second block at this step, their arguments are
\[
            x_2,\qquad x_2+(1-s_{22}/s_{21})u_1,
               \qquad x_2=x+s_{22}r_2 .
\]
Now $x_2$ is independent of the two arguments of the
first block, since $s_{22}\ne0$ and $r_2$ is fresh in
these three arguments. Bound only the fourth factor
by its supremum. The fourth root then costs at most
$B_{12,2}(B_{22,2}B_{22,\infty})^{1/2}$. This works
even when $s_{21}=s_{22}$. These steps use no information
on the sizes of the weights left to the last step. This
proves \eqref{eq:vn} with the stated choices of cost.

For $(n,q)=1$, expand the number of $m\sim M$ in
$a/n\bmod q$ by finite Fourier inversion. The constant
term is $M_0/q$ and the coefficient at frequency
$0<h<q$ is $O(1/\min(h,q-h))$ by the geometric sum.
Every representative is automatically coprime to $q$.
Use \eqref{eq:vn}, Lemma~\ref{lem:inverse} and
$d\ge q/(q_2(h,q))$. For $\sigma=2^{-k}$ we have
\[
  \sum_{h\le q/2}\frac{(h,q)^\sigma}{h}
      \ll \log(2q)\sum_{\ell\mid q}\ell^{\sigma-1}\ls1 .
\]
Since $N/(MJ)=H$, this proves \eqref{eq:transfer}.
Finally $q_2$ is powerful, meaning every prime that
occurs in it occurs to at least the second power.
Each such number has the form $u^2v^3$, so
\[
   \E_q q_2^\sigma
       \ll \sum_{\ell\ {\rm powerful}}\ell^{\sigma-1}
       \le \sum_{u,v\ge1}(u^2v^3)^{\sigma-1}\ll 1.
\]
This also includes $\ell=1$.
\end{proof}
\subsect{Using the comparison on an array}
For a linear combination of \eqref{eq:test} add the
individual costs multiplied by the absolute values
of their coefficients. The following consequence will
serve for both values of $s$.

\begin{cor}\label{cor:sample}
Let $G_0$ be a sequence on $\cI$. Suppose that for
each $q\sim Q$ we can express
\[
  \ind_{1\le n\le q\lfloor J\rfloor}|T_qG_0(n)|^2
\]
as a linear combination of \eqref{eq:test} of total
cost $\ls C(k)$ for each choice of $k$ used in the
expansion. Then
\begin{equation}\label{eq:usable}
 \E_\nu|TG_0|^2\ls J^{-1}\|G_0\|_2^2+
              HJ^2\sum_{k\in\{3,4,6\}} C(k)Q^{-1/2^k}.
\end{equation}
Use zero for an unused cost.
\end{cor}

\begin{proof}
The interval fits inside $[1,2N]$ and contains exactly
$\lfloor J\rfloor$ copies of each residue. Apply
\eqref{eq:transfer} term by term and multiply by
$J/\lfloor J\rfloor\le2$. The comparison term for the
sum of all the terms together is at most
$(M_0/M)\E_{y(q)}|T_qG_0(y)|^2$, by positivity of the
square. On averaging over $q$ this is $O(\|TG_0\|_2^2)$.
Use \eqref{eq:global} and the last bound of
Lemma~\ref{lem:sample}. Using several periods saves a
factor $J$ in the error compared to using a single period.
\end{proof}

We describe how we obtain such expansions. For
$n\in\cI$ and $r\sim Q$ write, extending $g$ by zero,
\begin{equation}\label{eq:expand}
 L_r g(n)=\frac1J\sum_{0<|i|\le 2J}g(n+ir)
   -\sum_{d\le J}\sum_{h\bmod d}^{*}
           \ind_{d\mid r}\frac{Q}{r}
                   \frac{\widehat g(h/d)}{N}\e(hn/d).
\end{equation}
The first sum costs $\ll\|g\|_\infty$ in supremum
norms, since the total absolute mass of the scalar
coefficients is bounded. The second costs
$\ll J\|g\|_2$ by \eqref{eq:lone}, with $\ind_{d\mid r}Q/r$
left in the weight of the block. Each of its phases
can be included in the single outside phase in
\eqref{eq:test}. In a product with the same $r$ the
costs multiply and the factors depending on $r$ alone
are multiplied into one weight.

We apply this description on $\cI$ with the shifted
sequences bounded on the whole of $\Z$. If $G_0$
is a linear combination of such expressions with one
block of total cost $\ls J^a$ in supremum norms, the
cost of $T_qG_0$ on $[1,q\lfloor J\rfloor]$ is
$\ls J^a+J\|G_0\|_2$. Indeed, $U_qG_0$ uses translates
$G_0(n+iq)$ with coefficient $1/J$. There are $O(J)$
possible integers $i$, since both $n$ and $n+iq$
run over intervals of length $O(N)$. This count holds
even if $\cI$ is far from zero. Intersect the translated
support with $[1,q\lfloor J\rfloor]$, replace each
factor $b(z)$ by $b(z+iq)$ on $[-12N,12N]$ and absorb
the constant from the phase into the coefficient.
Only at this stage do we require \eqref{eq:test} with
$I'\subset[-2N,2N]$. For $\Pi_q U_qG_0$ apply
\eqref{eq:lone}. Since we extend the sequences by zero,
a translation also preserves the upper bound given by
a second norm on the whole sequence. Upon squaring,
there are at most two blocks, with independent summation
variables even when both range over the same moduli.
We may then use the improved cost rule. In particular
one designated shifted factor in each block can always
be paid for with its second norm.

\subsect{Disjoint supports with a common sampled image}
We need the following way of splitting a sequence
$g$. The use of an affine map makes the operation
compatible with \eqref{eq:test}.

\begin{lem}\label{lem:color}
Let $\|g\|_2^2+\E_\nu U|g|^2\ls1$.
There is a partition of the integers of $\cI$ into
$X_1,\ldots,X_s$, with numbers $\rho_i\asymp1$, such
that
\begin{equation}\label{eq:color}
       g_i=\rho_i^{-1}\ind_{X_i}g,\qquad
             \E_\nu|Tg_i-Tg|^2\ls J^{-1}
                  \quad(1\le i\le s).
\end{equation}
On $\cI$ the indicators are linear combinations of
additive phases with sum of absolute coefficients
$O(\log(2N))$.
\end{lem}
\begin{proof}
Partition $G=\Z/P\Z$ into $s$ intervals of lengths
differing by at most one and take $\rho_i$ to be
the proportion of the $i$th interval. Take independent
uniform $\alpha,\beta$ in $G$. Give $n$ colour $i$ when
$\alpha n+\beta$ lies in this interval. At distinct
integers of $\cI$ these colours are pairwise independent
as the two evaluations are independent uniform elements
of $G$. Indeed, the difference between the two integers
has absolute value smaller than $P$. Denote expectation in the choice by $\E'$.
For each fixed $i,q,y$,
\[
   \E'|U_q(g_i-g)(y)|^2\ll J^{-1}U_q|g|^2(y).
\]
For $\Omega_q$ the individual coefficients in
\eqref{eq:omega} satisfy $|K_q(y,n)|\ls J/N$ by
$\sum_{d\mid q,d\le J}d\le J\tau(q)$. Thus
\[
   \E'|\Omega_q(g_i-g)(y)|^2\ls (J^2/N)\|g\|_2^2.
\]
Take the sampled average, using $N\ge J^3$, and sum
over $i$. Some choice bounds the sum by the asserted
quantity. Fourier expansion of the intervals gives the
last property by the geometric sum, also when $\alpha=0$.
\end{proof}
Consequently restricting a sequence to a colour before
translation costs only a factor $\ls1$ in the expansions
above. One multiplies the outside phase in
\eqref{eq:test} by the phase of the colour.

%% file: regularize.tex
\section{A local variance with its diagonal removed}\label{sec:reg}

We assume $s=2$ until the end of Section~\ref{sec:cost}
and put $\delta=H/J^2$. To use the mixed moment suggested in Section~\ref{sec:plan},
we want $d_F$ to be of order at most $1/J$ up to
factors $\ls1$, away from a small set. Its mean is already
of this order for every $F$ of bounded second norm. We
now minimize a penalty to control the set on which it is
larger. The main issue is what this does to $TF$ on the
chosen entries.

\subsect{A quadratic correction}
Take $A$ as in Theorem~\ref{th:main} and use
Lemma~\ref{lem:color} with $g=A$, which is allowed
since $U|A|^2\ll1$. Write $A_1,A_2$ for the resulting
parts. For $F$ supported on $X_1$ and $n\in X_2$ put
\[
  s_F(n)=\frac1J\E_r U_r^\circ |F|^2(n),\qquad
  t_F(n)=d_F(n)-s_F(n).
\]
In the square of the sum over other points in the class,
$s_F$ is the part with two equal summation indices, before
the projection is subtracted. By Lemma~\ref{lem:point},
$\|s_F\|_\infty\ls\|F\|_2^2/J$. We will see that subtracting
it removes a factor $F(n)$ from the first variation.

Let $e_0=1/J$ and use the continuously differentiable
function
\[
 \psi(t)=
  \begin{cases}
     0&t\le e_0,\\
     (t-e_0)^2/(2e_0)&e_0<t<2e_0,\\
     t-3e_0/2&t\ge 2e_0.
  \end{cases}
\]
Choose $F$ to minimize over complex sequences supported on $X_1$
\begin{equation}\label{eq:penalty}
     \cL(F)=\|A_1-F\|_2^2+J^7\E_{\cI}\ind_{X_2}\psi(t_F).
\end{equation}
Since the second term is nonnegative, the continuous
function $\cL$ tends to infinity as $\|F\|_2$ tends to
infinity. A global minimizer exists in finite dimension.
We need no convexity or uniqueness. Comparison with zero
gives
\begin{equation}\label{eq:Ltwo}
               \|A_1-F\|_2\le\|A_1\|_2,\qquad \|F\|_2\ll1.
\end{equation}
Write $p_r=L_r F$, $B=J^7\ind_{X_2}\psi'(t_F)$ and
$G_1=A_1-F$. Expressions restricted to a set are taken
as zero outside it.

\begin{lem}\label{lem:gradient}
At this minimizer
\begin{equation}\label{eq:grad}
 G_1=\ind_{X_1}\E_r\left[(U_r^\circ B)p_r
                               -\Pi_r U_r(Bp_r)\right]
\end{equation}
as functions on $\cI$. We have
\begin{align}
 0\le B\le J^7,\qquad \E_{\cI} B&\ll J,\qquad
                \E_{\cI} B d_F\ls1,\label{eq:Bbounds}\\
 \|F\|_\infty+\|G_1\|_\infty&\ls J^4.\label{eq:Fsup}
\end{align}
For $E_0=\{n\in X_2:t_F(n)>2/J\}$,
\begin{equation}\label{eq:Ezero}
  \E_{\cI}\ind_{E_0}\ll J^{-6},\qquad
  \E_{\cI}\ind_{E_0}d_F\ls J^{-7},\qquad
  d_F(n)\ls J^{-1}\quad(n\in X_2\setminus E_0).
\end{equation}
\end{lem}

\begin{proof}
Differentiate \eqref{eq:penalty} at $F$ in the direction
of any complex sequence $g$ on $X_1$, with a real
parameter.
The derivative divided by two is
\[
   \Re\ia{g}{F-A_1}+
   \Re\E_r\E_{\cI} B\,L_rg\,\ov{p_r}
   -\frac1J\Re\E_{\cI}g\,\ov F\,\E_r U_r^\circ B.
\]
We used symmetry of $U_r^\circ$ in the last term.
On sequences on $\cI$ the map $g\mapsto\Pi_r U_rg$
read at the integers is self-adjoint, by
\eqref{eq:omega}. Thus the middle term pairs $g$ with
$\E_r[U_r^\circ(Bp_r)-\Pi_r U_r(Bp_r)]$ under the real
inner product. On $X_2$ we have $p_r(l)=T_r F(l)$ since $F(l)=0$.
As $T_r F$ is periodic and $B$ vanishes outside $X_2$,
\[
 U_r^\circ(Bp_r)(n)=(U_r^\circ B)(n)
                    \left(p_r(n)+\frac{F(n)}J\right).
\]
The term containing $F(n)/J$ cancels the last term in
the derivative. Vanishing in every direction proves
\eqref{eq:grad}.

Taking $g=F$ in the derivative gives
\[
        0\le\E_{\cI} B t_F=\Re\ia{A_1-F}{F}\ll1 .
\]
Here $B$ vanishes for $t_F\le1/J$ and equals $J^7$
for $t_F\ge2/J$. Hence $\E_{\cI}B\ll J$ and
$\E_{\cI}\ind_{E_0}t_F\ll J^{-7}$. Adding back
$s_F\ls1/J$ gives \eqref{eq:Bbounds} and \eqref{eq:Ezero}.

It remains to bound \eqref{eq:grad} pointwise.
By \eqref{eq:Bbounds},
$\|B\|_2^2\le J^7\E_{\cI}B\ll J^8$.
Cauchy in each class and \eqref{eq:point} give
\[
     \E_r |U_r^\circ B(n)|^2
             \ll \E_r U_r^\circ |B|^2(n)\ls J^8.
\]
Use Cauchy in $r$ with $d_F(n)\ls1$ for the first term.
For each of the $O(J^2)$ possible
reduced fractions in the projection, the mean in $r$
of the absolute coefficient in \eqref{eq:omega} is
\[
        \ll\E_{\cI}\E_r B |p_r|
        \le (\E_{\cI} B)^{1/2}(\E_{\cI} B d_F)^{1/2}
        \ls J^{1/2}.
\]
This proves \eqref{eq:Fsup}, since $|A_1|\ll1$.
\end{proof}
\subsect{The first comparison}
In both applications of Corollary~\ref{cor:sample} we
will meet the same two cost bounds
\begin{equation}\label{eq:cost}
           C(3)=J^{20},\qquad C(4)=J^6,\qquad C(6)=0.
\end{equation}
With these bounds and $Q\ge J^{224}$, the error in
\eqref{eq:usable} is at most
\[
  HJ^2(J^{20} Q^{-1/8}+J^6 Q^{-1/16})
          \le 2H J^{-6}=2\delta J^{-4}.
\]

\begin{prop}\label{prop:regular}
For the chosen units $a_q$ and minimizer $F$,
\begin{equation}\label{eq:goodF}
                  \E_\nu |T A-T F|^2\ls J^{-1}.
\end{equation}
\end{prop}
\begin{proof}
In \eqref{eq:grad} the first term is a sum of functions
with one block and at most two shifted factors, of
type \eqref{eq:test} after the outside translation. Use $\|B\|_2\ll J^4$ to pay for
the shift in $U_r^\circ B$ by its second norm in the
first Cauchy step, in each block where it occurs.
For $p_r$ use \eqref{eq:expand}. A shifted $F$ costs
$\ls J^4$ by \eqref{eq:Fsup} and its projection costs
$\ll J$ by \eqref{eq:lone}. Even if the two slopes
coincide we can keep both factors. Thus the cost per
block is $\ls J^8$. The second term of \eqref{eq:grad}
before restriction is a sum of phases of total cost
$\ls J^{5/2}$ by the proof of \eqref{eq:Fsup}.

The colour restriction and the translates used to
expand $U_q G_1$ preserve these bounds up to factors
$\ls1$, by Section~\ref{sec:transfer}. The outside
projection $\Pi_q U_qG_1$ costs $O(J)$ by
\eqref{eq:Ltwo} and \eqref{eq:lone}. The square of
$T_qG_1$ therefore meets \eqref{eq:cost}, using only
$k=3$. We obtain $\E_\nu|TG_1|^2\ls1/J$ by
\eqref{eq:usable} and \eqref{eq:Ltwo}. Now use
$F=A_1-G_1$ and \eqref{eq:color}.
\end{proof}

%% file: dual.tex
\section{A mixed fourth moment}\label{sec:dual}

The sequence to be paired with the second part of $A$
will use $TF$. Before taking the adjoint, we project
$TF$ onto a disk containing the values of $TA$. This
retains a factor depending on the mean square that
we want to estimate. Write
\[
 V=TF,\qquad S=\E_\nu |TA|^2,\qquad S_+=S+1/J,
 \qquad R=1+\|TA\|_\infty\ls1 .
\]
Let $c=V/\max(1,|V|/R)$ entry by entry. Then $|c|\le|V|$.
Projection onto the disk is $1$-Lipschitz and fixes $TA$,
so \eqref{eq:goodF} gives
\begin{equation}\label{eq:c}
        \E_\nu |c-TA|^2\ls J^{-1},\qquad
                   \E_\nu |c|^2\ls S_+ .
\end{equation}
Define
\[
  f=\ind_{X_2}T^*(\mu c),\qquad u=\|f\|_2,\qquad Z=Tf .
\]
By \eqref{eq:color}, \eqref{eq:c} and Cauchy's inequality,
\[
  |S-\ia{A_2}{f}|=|S-\E_\nu (TA_2)\ov c|
                 \ls J^{-1/2}\sqrt{S_+}.
\]
Indeed $A_2$ is supported on $X_2$. Since $\|A_2\|_2\ll1$,
we can absorb the square root to obtain
\begin{align}
  S_+&\ls u+J^{-1},\label{eq:targetS}\\
  \|f\|_\infty+\|Z\|_\infty&\ls H,\qquad
        u\ls \sqrt{H/J}\le\sqrt J . \label{eq:f}
\end{align}
Here the supremum estimates follow from \eqref{eq:inf}
and $|\mu c|\le HR$. Also \eqref{eq:global} and duality
give $u\ls J^{-1/2}\|\mu c\|_2\ls\sqrt{H/J}$ since
$\E_0\mu\ll1$. In this and later absorptions we can
start with any sufficiently small multiple of the
desired $\eps$ in estimates with $\ls$.

\subsect{A weight for each row}
Although we control the mean of the row energies, we
will need to limit the cost of projecting on any one
row. Take
\begin{equation}\label{eq:weight}
 w_r=(1+J\E_{y(r)}|V_r(y)|^2)^{-1},\quad
 W_r=w_r|V_r|^2,\quad D_0=U^* W,\quad Y=\E_0 W|Z|^2 .
\end{equation}
We have $0<w_r\le1$ and $\E_{y(r)}W_r(y)\le J^{-1}$.
The sampled mass of each row is $O(1/Q)$, so
\[
                \E_\nu w^{-1}\ll1+J\|V\|_2^2\ls 1
\]
by \eqref{eq:global}. Since $\ia{f}{T^*(\mu c)}=u^2$,
\begin{equation}\label{eq:lower}
 u^4=|\E_\nu Z\ov c|^2
       \le(\E_\nu w^{-1})\,\E_\nu w|V|^2|Z|^2\ls H Y.
\end{equation}
Here we used $|c|\le|V|$ and then \eqref{eq:density}.
This is where the factor $H$ is paid. Our aim is
$Y\ls J^{-2}(S_++u^2+\delta)$.

\subsect{Projection of the weighted product}
We record the bound used with both two and three colours.

\begin{lem}\label{lem:cap}
Suppose $W$ is any nonnegative array with
$\E_{y(r)}W_r(y)\le J^{-1}$ for every $r$. Then for
every array $Z$,
\begin{equation}\label{eq:cap}
     \|\E_r\Pi_r(W_r Z_r)\|_2^2\ls J^{-1}\E_0 W|Z|^2 ,
\end{equation}
where the norm is on $\cI$.
\end{lem}
\begin{proof}
For a reduced fraction $b/d$ of denominator $d\le J$
the squared absolute coefficient is
\begin{align*}
 \abs{\E_r \ind_{d\mid r}\E_{y(r)}
                   W_r(y)Z_r(y)\e(-by/d)}^2
   &\ll \frac1{Jd}\E_r\ind_{d\mid r}
                     \E_{y(r)} W_r(y)|Z_r(y)|^2 .
\end{align*}
This is Cauchy with weight $\ind_{d\mid r}W_r$ and
$\E_r\ind_{d\mid r}\ll1/d$. Sum over the at most $d$
numerators and then over $d\mid r$, using $\tau(r)\ls1$.
By the dual of \eqref{eq:smallLS} the resulting bound
for the squared norm is $\ls (\E_0 W|Z|^2)/J$.
\end{proof}

\subsect{Terms at the point of observation}
Put $z_r=L_r f$ and recall $p_r=L_r F$. On $X_2$
we have $V_r=p_r$ and $Z_r=z_r+f/J$, by disjointness
of the supports. Therefore
\begin{align}
    \ind_{X_2}T^*(WZ)&=G_2+\frac{D_0}J f,\label{eq:split}\\
  G_2 &= \ind_{X_2}\E_r\big[w_r |p_r|^2 z_r-\Pi_r(W_r Z_r)\big].
                                                      \label{eq:G2}
\end{align}
On $X_2$ we have $0\le D_0\le d_F$, so
\begin{equation}\label{eq:D}
  \frac1J\E_{\cI}D_0 |f|^2
       \ls J^{-2}u^2+H^2J^{-8}
       \le J^{-2}u^2+\delta^2 J^{-4}.
\end{equation}
Use \eqref{eq:Ezero} off $E_0$ and the mean of $d_F$
on $E_0$ together with \eqref{eq:f}.

\begin{lem}\label{lem:G2}
We have
\begin{equation}\label{eq:G2norm}
                \|G_2\|_2^2\ls J^{-1}Y+J^{-4}u^2+H^2 J^{-7}.
\end{equation}
\end{lem}
\begin{proof}
The projection is covered by Lemma~\ref{lem:cap}.

The squared modulus of the first average in \eqref{eq:G2}
is at most
\[
                  d_F\,\E_r w_r|p_r|^2 |z_r|^2
\]
by Cauchy. On $E_0$ it is safer to use
the supremum of $z_r$ directly. By \eqref{eq:f} it is
$\ls H$. Thus the contribution from $E_0$ is
\begin{equation}\label{eq:safe}
 \E_{\cI}\ind_{E_0}
       \abs{\E_r w_r |p_r|^2 z_r}^2
       \ls H^2\E_{\cI}\ind_{E_0}d_F^2
       \ls H^2 J^{-7}=\delta^2 J^{-3}.
\end{equation}
We used $\|d_F\|_\infty\ls1$ and \eqref{eq:Ezero}.
This estimate explains the factor $J^7$ in the penalty.
The two functions $|p_r|^2$ and $|z_r|^2$ may be large
on the same rows.

On $X_2\setminus E_0$ take out $d_F\ls J^{-1}$.
Since $p_r=V_r$ and $z_r=Z_r-f/J$ there, the
remaining average is at most
\begin{align*}
 \E_{\cI}\ind_{X_2\setminus E_0}\E_r w_r|p_r|^2|z_r|^2
 &\le 2\E_{\cI}\E_r W_r|Z_r|^2+
       \frac{2}{J^2}\E_{\cI}\ind_{X_2\setminus E_0}D_0|f|^2\\
 &\ls Y+J^{-3}u^2 .
\end{align*}
Each class has $O(J)$ representatives and
$D_0\le d_F\ls J^{-1}$ on this set. This proves
\eqref{eq:G2norm} after restoring the factor $J^{-1}$.
\end{proof}

%% file: costs.tex
\section{The second comparison}\label{sec:cost}

We check in detail the expansion needed for the mixed
moment. The point of the improved cost in
Section~\ref{sec:transfer} is that the large bound for
$\|F\|_\infty$ can be afforded when there are two
distinct shifts, as well as when shifts coincide.

\begin{lem}\label{lem:cost}
The bounds \eqref{eq:cost} apply to $G_0=G_2$ in
\eqref{eq:usable}.
\end{lem}
\begin{proof}
Use \eqref{eq:expand} for $p_r,z_r$. The following
table gives upper bounds up to factors $\ls1$. In the
last column we sum the costs of the coefficients at all
$d\le J$ before restricting to $d\mid r$.
\[
\begin{array}{c|ccc}
 &\text{shift, supremum}&\text{shift, second norm}
                  &\text{projected part}\\ \hline
 p_r & J^4 & 1 & J\\
 z_r & J^2 & J^{1/2} & J^{3/2}
\end{array}
\]
The bounds follow from \eqref{eq:Ltwo}, \eqref{eq:Fsup},
\eqref{eq:f} and \eqref{eq:lone}. The sum of the
absolute scalar coefficients of the shifts is $O(1)$.
A translation of the functions in the table has the
same bounds, as we extend by zero on the integers.

The outside restriction to $X_2$ costs a factor
$\ls1$ and will be understood.

For $G_2$, the part $\E_r\Pi_r(W_r Z_r)$ is a sum
of $O(J^2)$ phases. Each coefficient is bounded in
absolute value by
\[
           \E_r \|Z\|_\infty\E_{y(r)}W_r(y)
                           \ll \|Z\|_\infty/J\ls J .
\]
Thus this part has cost $\ls J^3$ without shifted factors.
For the outside projection $\Pi_q U_qG_2$, the cost
on each row is $\ll J\|G_2\|_2\ls J^2$ by \eqref{eq:lone}
and \eqref{eq:G2norm}, since $Y\ll\|Z\|_\infty^2/J\ls J^3$.
The shifts of $G_2$ in $U_qG_2$ are handled as in
Proposition~\ref{prop:regular}.

It remains to consider $\E_r w_r |p_r|^2 z_r$ in
\eqref{eq:G2}. Expand each factor into its shifted and
projected parts. When squaring, there are at most two
blocks of this form. In any term where each block has
at most two distinct slopes, combine equal slopes.
Supremum norms give cost $\ls J^{4+4+2}=J^{10}$ per
block. The squared expansion of this kind therefore
meets \eqref{eq:cost} for $k=3$.

Otherwise take a block with three distinct slopes first.
It contains two shifted copies of $F$, one conjugated,
and one shifted copy of $f$. Order the copies of $F$
first. Their second norms cost $O(1)$ and the copy of
$f$ costs $\ls J^2$. If the other block also uses two
shifts of $F$, order those first as well. Use the
improved cost of Section~\ref{sec:transfer}. Its first
$F$ costs $O(1)$ and its second $F$ costs
\[
                 \ll(\|F\|_2\|F\|_\infty)^{1/2}\ls J^2 .
\]
This choice is allowed even if these last two slopes
coincide. With the remaining factor from $z_r$, the cost
of the second block is $\ls J^4$. If there is only one
shifted $F$ in that block, take it first at cost $O(1)$.
The projected part of $p_r$ costs $\ls J$ per occurrence,
so the bound $\ls J^4$ still holds with one or zero shifted
copies of $F$. Terms coming entirely from either of the
projections treated above cost at most $\ls J^3$.

We have thus obtained a total cost $\ls J^{2+4}$ for
$k=4$. The split by coincidences only partitions the
tuples of shifts, and the number of choices of types
of terms is bounded. In particular we have paid for
all shifts before using the cost bound. This proves
\eqref{eq:cost} for the square in \eqref{eq:usable}.
\end{proof}

\subsect{The upper bound for the mixed moment}
As $G_2$ is supported on $X_2$, the definition of $f$
gives an exact identity. By \eqref{eq:c},
\eqref{eq:usable} and Lemma~\ref{lem:cost},
\begin{align}
  |\ia{G_2}{f}|&=|\E_\nu (TG_2)\ov c|
       \ls \sqrt{S_+}\big(J^{-1/2}\|G_2\|_2+
                                      J^{-2}\sqrt\delta\big)\notag\\
   &\ls \sqrt{S_+}\big(J^{-1}\sqrt Y+
                           J^{-2}(u+\sqrt\delta)\big). \label{eq:G2pair}
\end{align}
For the second line we used \eqref{eq:G2norm},
$H^2J^{-7}=\delta^2 J^{-3}$ and $0<\delta\le1$.
Now $Y=\ia{T^*(WZ)}{f}$. Combining \eqref{eq:split},
\eqref{eq:D} and \eqref{eq:G2pair}, and absorbing the
square root of $Y$, gives
\[
        Y\ls J^{-2}(S_++u^2+\delta).
\]
Here we used $2ab\le a^2+b^2$ also on the products
$\sqrt{S_+}(u+\sqrt\delta)$. Hence by \eqref{eq:lower}
and \eqref{eq:targetS},
\[
        u^4\ls \delta(u+J^{-1}+u^2+\delta).
\]
If $u\ge1$, the parenthesis is $O(u^2)$ and
$u\ls\delta^{1/2}$. For $J^{-1}+\delta\le u\le1$
divide by $u$. In the remaining case use
$J^{-1}+\delta\le2\delta^{1/3}$ since $\delta\ge J^{-2}$.
Thus $u\ls \delta^{1/3}$. By \eqref{eq:targetS}
we have proved, for all choices of the units and $s=2$,
\begin{equation}\label{eq:additive}
                   \E_\nu |TA|^2\ls (H/J^2)^{1/3}.
\end{equation}
The reader interested in this case alone can go directly
to Section~\ref{sec:complete}.

%% file: colors.tex
\section{Observing one colour from the other two}\label{sec:colors}

In this section and the next take $s=3$. We give a
second argument for the sampled mean square. We will
construct three sequences whose images under $T$ are
close to one another on the sample. The input this
time will be an adjoint, so that each sequence has a
useful inner product bound against the functions of
Section~\ref{sec:transfer}. We begin by controlling
the size of this adjoint.

\subsect{The number of times an integer is sampled}
By \eqref{eq:U}, the density of the sample lifted
back to the integers is $U^*\mu$. We use the
following estimate only in the case $s=3$.

\begin{lem}\label{lem:incidence}
With $M_0=\#\{m\sim M\}$ we have
\begin{equation}\label{eq:R}
  U^*\mu(n)=\E_q \frac{H M_0}{q}\ind_{(n,q)=1}+R_0(n),
  \qquad \|R_0\|_2\ls HJ Q^{-1/80}\le J^{-14}.
\end{equation}
\end{lem}
\begin{proof}
For $\|g\|_2=1$ the result of
\cite[Theorem~2.1]{Pouly2026NumeratorsVtwo} gives
\begin{align*}
 \E_q\max_{\substack{b\bmod q\\q/(b,q)\ge\sqrt Q}}
  \frac1N\abs{\sum_{\substack{n\in\cI\\(n,q)=1}}g(n)\e_q(b/n)}
 &\ls \sqrt{\frac{N'}N}\big(
          Q^{-1/80}(Q/N')^{1/5}+(N')^{-1/34}+Q^{-1/4}\big)\\
 &\ll J Q^{-1/80}.
\end{align*}
Take the dyad $(N',2N']$ containing $\cI$ and extend
$g$ by zero. In that theorem the length parameter is
$N'$ and the unnormalized second norm is $\sqrt N$.
Take $\sqrt Q$ for the lower bound on the reduced
denominator. Apply Cauchy over the moduli, use $N'\ge Q$
and recall $N'/N\le J^2$.
Expand the count of $m\sim M$ in the class $a_q/n$ by
Fourier inversion as in Lemma~\ref{lem:sample}. For
a frequency $0<|l|\le q/2$, the numerator $b=l a_q$
has $(b,q)=(l,q)$. The total cost of the frequencies
with $q/(l,q)<\sqrt Q$ is
\[
  O\left(\sum_{\substack{d\mid q\\d>\sqrt Q}}
           \sum_{\substack{1\le l\le q/2\\d\mid l}}1/l\right)
             \ls Q^{-1/2}.
\]
Use the trivial estimate for these and the displayed
maximum for the rest, whose total cost is logarithmic
on each row. This bounds $|\ia{R_0}{g}|$ as required,
and $3+1-1472/80<-14$.
\end{proof}

\subsect{A normalized test}
Again let $S=\E_\nu|TA|^2$. The desired bound
$(H/J^3)^{1/7}$ is at least $1/J$, so assume $S\ge1/J$.
This time put
\[
      c=TA/\sqrt S,\quad h=T^*(\mu c),\quad
      h_*=\ind_{|R_0|\le1}h .
\]
Then $\E_\nu|c|^2=1$ and $\ia{A}{h}=\sqrt S$.
By \eqref{eq:inf} and \eqref{eq:variation},
$|h|\ls S^{-1/2}(U^*\mu+1)$. It follows that
\begin{equation}\label{eq:hinf}
     \|h_*\|_\infty\ls S^{-1/2},\qquad
           \|h-h_*\|_2\ls S^{-1/2}\|R_0\|_2\ls J^{-13}.
\end{equation}
Here $HM_0/q\ll1$, so $U^*\mu+1\ll|R_0|$ on
$|R_0|>1$. On the support of $h_*$ the density is
bounded. In particular
\[
     \E_\nu |Uh_*|^2\ll \E_\nu U|h_*|^2
              =\E_{\cI}(U^*\mu)|h_*|^2\ll\|h_*\|_2^2.
\]
Together with \eqref{eq:variation} this gives
\[
 \|h_*\|_2^2=\ia{h_*}{h}=\E_\nu (Th_*)\ov c
      \le(\E_\nu|Th_*|^2)^{1/2}\ls\|h_*\|_2 .
\]
Thus $\|h_*\|_2\ls1$. We will return to the inequality
\begin{equation}\label{eq:return}
     S\ll\|h\|_2^2\ls (\E_\nu|Th_*|^2)^{1/2}+J^{-26},
\end{equation}
using the disjoint supports of $h_*$ and $h-h_*$.

Apply Lemma~\ref{lem:color} to $h_*$. Denote the
three sequences by $h_i$, with $V_i=Th_i$. Thus
\begin{equation}\label{eq:hi}
 \|h_i\|_2\ls1,\qquad
 \|h_i\|_\infty+\|V_i\|_\infty\ls S^{-1/2}\le\sqrt J,
 \qquad \E_\nu |V_i-Th_*|^2\ls1/J.
\end{equation}
Our reason for choosing the adjoint is that every
$G_0$ supported on $X_i$ satisfies
\begin{equation}\label{eq:testhi}
  |\ia{G_0}{h_i}|
   \ll (\E_\nu |TG_0|^2)^{1/2}+
                      \|h-h_*\|_2\|G_0\|_2 .
\end{equation}
Indeed, use $\rho_i\asymp1$ and
$\ia{G_0}{h}=\E_\nu(TG_0)\ov c$.
When using \eqref{eq:usable} here, the last summand is
absorbed by the term $O_*(J^{-1/2}\|G_0\|_2)$, where
$O_*$ has the same convention as $\ls$.

\subsect{Testing the local variance}
We first need a bound at points of the second and
third colours. The following weighted form will also
control a small exceptional set in a spectral argument.

\begin{lem}\label{lem:local}
For every $g$ vanishing on $X_1$,
\begin{equation}\label{eq:firstcolor}
  \E_{\cI}|g|^2\E_r |V_{1,r}|^2
           \ls J^{-1}\|g\|_2^2+J^{-20}\|g\|_\infty^2 .
\end{equation}
\end{lem}

\begin{proof}
Take $0\le B\le 1$ vanishing on $X_1$, and put
\[
   b=\E_{\cI}B,\qquad D=\E_{\cI} B\,\E_r|V_{1,r}|^2 .
\]
We prove $D\ls b/J+J^{-20}$, which gives
\eqref{eq:firstcolor} by scaling. Define
\[
  G_0=\ind_{X_1}\E_r\big[(U_r^\circ B)L_r h_1
                          -\Pi_r U_r(BV_{1,r})\big].
\]
The same cancellation as in \eqref{eq:grad} gives
\begin{equation}\label{eq:DG}
  D=\ia{G_0}{h_1}+
           J^{-1}\E_{\cI}|h_1|^2\E_r U_r^\circ B.
\end{equation}
Indeed, on $X_1$, $U_r(BV_{1,r})=(U_r^\circ B)V_{1,r}$.
Move $T_r$ to the other side of the inner product on
integers, using symmetry of $U_r$ read on $\cI$ and
of $\Pi_r U_r$. Then use $V_{1,r}=L_r h_1+h_1/J$.
By \eqref{eq:point}, the last summand of \eqref{eq:DG}
is $\ls b/J$.

We claim
\begin{equation}\label{eq:gtestnorm}
                  \|G_0\|_2^2\ls b(D+b/J^2).
\end{equation}
For the unprojected part, Cauchy with weight $U_r^\circ B$
extracts the factor $\E_r U_r^\circ B\ls b$ pointwise.
For the remaining average we have
\[
 \E_{\cI}\ind_{X_1}\E_r(U_r^\circ B)|L_r h_1|^2
               \ls D+b\|h_1\|_2^2/J^2 .
\]
To see this, replace $L_r h_1$ by $V_{1,r}-h_1/J$.
The square of the first term is periodic. Move $U_r$
from $B$ to this square and use the $O(J)$ representatives
per class. The second term uses the same pointwise
bound on $\E_r U_r^\circ B$. For the projected part
of $G_0$ before restriction to $X_1$, the coefficient
at a reduced fraction $a/d$, $d\le J$, has squared
modulus
\[
 \abs{\E_r\ind_{d\mid r}\frac Qr
              \E_{\cI} B(n)V_{1,r}(n)\e(-an/d)}^2
   \ll \frac bd \E_r\ind_{d\mid r}\E_{\cI} B |V_{1,r}|^2 .
\]
Use Cauchy with weight $\ind_{d\mid r}B$. Sum over
the numerators and $d\mid r$ as in Lemma~\ref{lem:cap}
and apply the dual of \eqref{eq:smallLS}. This proves
\eqref{eq:gtestnorm}.

Finally, the first part of $G_0$ has at most two
shifts, of total cost $\ls J$ by \eqref{eq:expand}
and \eqref{eq:hi}. The projection costs $\ls J^2$
by summing over the fractions and using Cauchy and
$\E_{\cI}|V_{1,r}|^2\ls1$ for each $r$. For $T_q G_0$
the cost is $\ls J^3$, including the outside
projection and the colour restriction. Hence
\eqref{eq:usable} applies with $k=3$, $C(3)=J^6$.
The error is at most $J^{11-1472/8}$. Equations
\eqref{eq:testhi}, \eqref{eq:DG} and \eqref{eq:gtestnorm}
give
\[
  D\ls b/J+J^{-1/2}\sqrt{b(D+b/J^2)}+J^{-20}.
\]
Absorbing the square root proves the assertion.
\end{proof}

%% file: spectral.tex
\section{A sixth moment from a spectral projection}\label{sec:spectral}

For the first two colours use the row weight of
Section~\ref{sec:dual}, this time with $V_1$.
Set
\[
  w_r=(1+J\E_{y(r)}|V_{1,r}(y)|^2)^{-1},\qquad
  W_1=w|V_1|^2,\quad D_1=U^* W_1,\quad Y_2=\E_0 W_1 |V_2|^2 .
\]
Then $\E_\nu w^{-1}\ls1$ by \eqref{eq:global} and
\eqref{eq:hi}, and $\E_{y(r)}W_{1,r}(y)\le1/J$.

\begin{lem}\label{lem:four}
We have $Y_2\ls J^{-2}$.
\end{lem}
\begin{proof}
Put
\[
  G_0=\ind_{X_2}\E_r\big[W_{1,r} L_r h_2
                                  -\Pi_r(W_{1,r} V_{2,r})\big].
\]
Since $V_2=Th_2$,
\begin{equation}\label{eq:Y2}
         Y_2=\ia{G_0}{h_2}
                   +J^{-1}\E_{\cI}|h_2|^2D_1.
\end{equation}
The last term is $\ls J^{-2}$ by Lemma~\ref{lem:local}
with $g=h_2$, since $D_1\le\E_r|V_{1,r}|^2$.
Lemma~\ref{lem:cap} bounds the projected part of
$G_0$ in squared norm by $O_*(Y_2/J)$.

For the other part, Cauchy's inequality gives a pointwise
bound for its square of $D_1|g|^2$, where
\[
       |g|^2=\ind_{X_2}\E_r W_{1,r}|L_r h_2|^2\ls J^2
\]
by \eqref{eq:hi}. We have
\[
 \E_{\cI}|g|^2\ll Y_2+J^{-2}\E_{\cI}|h_2|^2D_1\ls Y_2+J^{-3},
\]
by counting representatives and using
$L_r h_2=V_{2,r}-h_2/J$. Apply Lemma~\ref{lem:local}
to this $g$ to get
\begin{equation}\label{eq:Y2g}
               \|G_0\|_2^2\ls Y_2/J+J^{-4}.
\end{equation}

On $X_2$ we may use $V_{1,r}=L_r h_1$. Thus the
first part has at most three shifts and costs $\ls J^3$
by \eqref{eq:expand} and \eqref{eq:hi}. The projected
part costs $\ls J^2\|W_1\|_\infty\|V_2\|_\infty\ls J^{7/2}$.
Since $Y_2\ls1$ by the row bound for $W_1$ and
\eqref{eq:hi}, the outside projection costs $\ls J$.
Use \eqref{eq:usable} with $k=4$ and $C(4)=J^8$.
The error is at most $J^{13-1472/16}=J^{-79}$.
Combining \eqref{eq:testhi}, \eqref{eq:Y2} and
\eqref{eq:Y2g}, we have
\[
                Y_2\ls J^{-1}\sqrt{Y_2}+J^{-2}.
\]
This proves the lemma.
\end{proof}

\subsect{Attaching the third colour}
Set
\[
       W=w|V_1|^2|V_2|^2,\qquad D_2=U^*W .
\]
We have
\begin{equation}\label{eq:avgD}
 \|W\|_\infty\ls S^{-2}\le J^2,\qquad
              \E_{\cI}D_2\ll\E_0 W=Y_2\ls J^{-2}.
\end{equation}
On the other hand, $W\ls S^{-1}|V_1|^2$, so for every
$g$ supported on $X_3$, Lemma~\ref{lem:local} gives
\begin{equation}\label{eq:D2}
 \E_{\cI} D_2 |g|^2
      \ls S^{-1}\big(J^{-1}\|g\|_2^2+J^{-20}\|g\|_\infty^2\big).
\end{equation}
This bound for the weighted mean is weaker in $J$ than
\eqref{eq:avgD}. We will only need \eqref{eq:D2} on a
part of the sequence with small second norm.

On the space of sequences supported on $X_3$ define
\begin{align}
  K g&=\ind_{X_3}T^*(W T g)-D_2 g/J\notag\\
     &=\ind_{X_3}\E_r\big[W_r L_r g-\Pi_r(W_r T_r g)\big].
                                                   \label{eq:K}
\end{align}
The first expression shows that $K$ is Hermitian and
the second gives
\begin{equation}\label{eq:Ksup}
                   \|K g\|_\infty\ls J^4\|g\|_2.
\end{equation}
Indeed, for the first term use \eqref{eq:avgD} and
the pointwise bound on $d_g$ in \eqref{eq:point}.
The projection involves $O(J^2)$ possible reduced
fractions, each with a coefficient of absolute value
$\ll\|W\|_\infty\|g\|_2$ by the individual row estimate
of Lemma~\ref{lem:basic}.

Write $h_3=F+G_3$ according to the orthogonal spectral
subspaces of $K$ for $|\lambda|\le J^{-3}$ and
$|\lambda|>J^{-3}$, respectively. Then
\begin{equation}\label{eq:large}
  \|KF\|_2\le J^{-3}\|F\|_2,\qquad
  G_3=K g,\qquad \|g\|_2\le J^3\|G_3\|_2\ls J^3.
\end{equation}
In the last subspace we divided each coefficient by
its eigenvalue. Thus $\|G_3\|_\infty\ls J^7$ by
\eqref{eq:Ksup}.

\begin{lem}\label{lem:removed}
The part of the sequence removed by this projection
satisfies
\begin{equation}\label{eq:gone}
       \|G_3\|_2^2\ls J^{-1},\qquad
                       \E_\nu |T G_3|^2\ls J^{-2}.
\end{equation}
\end{lem}

\begin{proof}
We check the cost in \eqref{eq:usable}. On $X_3$ the
four factors of $W_r$ other than $w_r$ use only
$L_r h_1,L_r h_2$ and their conjugates. Their total
cost is $\ls J^4$. For $L_r g$ in \eqref{eq:K}, take a
shifted $g$ first in the Cauchy argument for the block
containing it. This costs $\ls J^3$ by \eqref{eq:large}
even if the other block also uses a shifted $g$.
The projected part of $L_r g$ costs $\ll J\|g\|_2\ls J^4$.
Consequently we pay at most $O_*(J^8)$ for the first
term of the average in \eqref{eq:K}, with at most five
shifts. For the other term, summing over the same
fractions as in \eqref{eq:Ksup} costs $\ls J^7$.
For the outside projection $\Pi_q U_qG_3$ the cost
is $\ll J\|G_3\|_2\ls J$. The colour and translations
are covered as before.

We can therefore take $k=6$ and $C(6)=J^{16}$ for the
square. The error in \eqref{eq:usable} is at most
\[
               HJ^{18} Q^{-1/64}\le J^{21-1472/64}=J^{-2}.
\]
Since $\ia{G_3}{h_3}=\|G_3\|_2^2$, \eqref{eq:testhi}
now gives
\[
              \|G_3\|_2^2\ls J^{-1/2}\|G_3\|_2+J^{-1}.
\]
This proves the first assertion. Return to
\eqref{eq:usable} for the second.
\end{proof}

For $G_3$, equations \eqref{eq:D2} and \eqref{eq:gone}
give
\[
   \E_{\cI}D_2 |G_3|^2\ls S^{-1}(J^{-2}+J^{-20}J^{14})
                              \ll S^{-1}J^{-2}.
\]
For $h_3$ use \eqref{eq:hi} and \eqref{eq:avgD} to
get the same bound. Since $F=h_3-G_3$, it follows from
\eqref{eq:K} and \eqref{eq:large} that
\begin{equation}\label{eq:six}
      \E_0 W |TF|^2=\ia{K F}{F}+
                     J^{-1}\E_{\cI}D_2 |F|^2
                      \ls S^{-1}J^{-3}.
\end{equation}
Here $S\ls1$ by \eqref{eq:inf}. The factor $J^{-1}$
from the first part of \eqref{eq:gone} is essential
when using the weighted bound \eqref{eq:D2}.

\subsect{Comparison of the three images}
By \eqref{eq:hi} and \eqref{eq:gone}, each of
$V_1,V_2,TF$ differs from $Th_*$ by a function whose
sampled mean square is $\ls J^{-1}$. The modulus of
$Th_*$ is bounded by the minimum of the three moduli
plus the sum of the three absolute differences.
The square of this minimum is at most the $2/3$ power
of the product. By H\"older, \eqref{eq:density} and
\eqref{eq:six},
\begin{align*}
 \E_\nu |Th_*|^2
 &\ls J^{-1}+\E_\nu |V_1V_2 T F|^{2/3}\\
 &\le J^{-1}+(\E_\nu W|TF|^2)^{1/3}
                            (\E_\nu w^{-1/2})^{2/3}\\
 &\ls J^{-1}+\big(H/(SJ^3)\big)^{1/3}.
\end{align*}
Use \eqref{eq:return}, $H\ge1$ and $S\ls1$ to conclude
$S^2\ls (H/(SJ^3))^{1/3}$. Thus for $s=3$ we obtain
\begin{equation}\label{eq:additive3}
                      \E_\nu |TA|^2\ls (H/J^3)^{1/7}.
\end{equation}

%% file: complete.tex
\section{Returning to Dirichlet characters}\label{sec:complete}

The additive projection was chosen to make the large
sieve effective on the full array. We now show that it
is harmless for \eqref{eq:delta}. For functions on
$\unit$ let $\cL_{q,D}$ denote the orthogonal projection
onto Dirichlet characters of conductor at most $D$, using
the uniform probability measure on the units. Functions
on all classes will be restricted to the units before
applying this projection.

\begin{lem}\label{lem:short}
Let $\mathcal X$ be any set of characters modulo $q$
of conductor at most $J$ and let $b_\chi$ be any complex
numbers. For any unit $a$ we have
\begin{align}
 \frac1M\sum_{\substack{m\sim M\\(m,q)=1}}
          \abs{\sum_{\chi\in\mathcal X} b_\chi\chi(a/m)}^2
  &=\frac{\vp(q)}q\sum_{\chi\in\mathcal X}|b_\chi|^2
      +O\left(\frac{J^2\tau(q)}M
                  \left(\sum_{\chi\in\mathcal X}|b_\chi|\right)^2\right).
                                                        \label{eq:mcomp}
\end{align}
The same holds with $\chi(m)$ in the inner sum.
\end{lem}
\begin{proof}
Expand the square. For any pair, their product with
one conjugated, taken on the units, is induced by a
character on the least common multiple $l$ of the two
conductors, with $l\mid q$ and $l\le J^2$. To enforce the
units modulo $q$, use inclusion-exclusion over divisors
of the product of those primes dividing $q$ and not $l$.
For a divisor $b$ in this sum we write $m=bm'$ and
complete the $m'$ sum in periods of length $l$.
The error per divisor is $O(l)$ and the density term
is $\vp(q)/q$ for equal characters, zero otherwise.
This proves \eqref{eq:mcomp}, since the phases at $a$
have modulus one and cancel for equal characters.
\end{proof}

\subsect{Removing the small denominators}
On the units, every additive mode of denominator
$d\mid q$ with $d\le J$ is the pullback of a function
on $(\Z/d\Z)^\times$. Expanding there in multiplicative
characters shows that
\begin{equation}\label{eq:proj}
      (1-\cL_{q,J})U_q A=(1-\cL_{q,J})T_q A .
\end{equation}
At $y=a_q/m$ for $(m,q)=1$, the left side is
$J^{-1}\sum_{n\in\cI}A(n)\Delta_{q,J}(mn;a_q)$, by
orthogonality. When $(m,q)>1$ the latter sum vanishes.

Apply Lemma~\ref{lem:short} to $\cL_{q,J}T_q A$.
There are at most $\sum_{d\le J}\vp(d)\ll J^2$
characters, with coefficients $\ls1$ by \eqref{eq:inf}.
The main term in \eqref{eq:mcomp} is at most
$q^{-1}\sum_{y\bmod q}|T_q A(y)|^2$ by contraction on
the units. On averaging,
\[
   \E_\nu|\cL_{q,J}T_q A|^2
       \ls \|TA\|_2^2+J^6/M\ls J^{-1},
\]
where $M\ge Q/J^s\ge J^{222}$. In either case
$J^{-1}\le(H/J^s)^{\gamma_s}$. Using \eqref{eq:additive}
or \eqref{eq:additive3} in \eqref{eq:proj} now proves
\eqref{eq:main} without the interval supremum, since
we can take the maximizing $a_q$ separately for each $q$.

\subsect{Independent cutoffs}
We record the interval argument also for the next
section. Suppose $K_{q,a,m}(n)$ is any family of kernels
independent of $A$ and put
\[
  \cR(K,A)=
   \left(\frac{1}{QM}\sum_{q\sim Q}\max_a^*
    \sum_{m\sim M}\abs{\sum_{n\in\cI} A(n)K_{q,a,m}(n)}^2
   \right)^{1/2}.
\]
Write $\cR^*(K,A)$ for the same expression with an
interval supremum inside the sum over $m$. Take
$L=\lceil 4N\rceil$. For $n\in\cI$ the Fourier expansion
of $\ind_I(n)$ modulo $L$ has coefficients at
$|h|\le L/2$ bounded by $O(1/(1+|h|))$ for every $I$,
by the geometric sum. Indeed the points in $I$ give
a consecutive arc even if its image crosses zero.
Use only one representative per frequency. Taking absolute values before the
supremum and applying the triangle inequality for the
successive norms gives
\begin{equation}\label{eq:cut}
       \cR^*(K,A)\ll\sum_{|h|\le L/2}
         \frac{\cR(K,A_h)}{1+|h|},\qquad A_h(n)=A(n)\e(hn/L).
\end{equation}
All $A_h$ still have modulus at most one. For
$K_{q,a,m}(n)=J^{-1}\Delta_{q,J}(mn;a)$ this completes
Theorem~\ref{th:main} after absorbing the logarithm.
We applied this argument before imposing any
Siegel--Walfisz condition, since such a condition need
not survive the additive twist.

%% file: primes.tex
\section{Reducing the conductor cutoff}\label{sec:conductor}

To compare scales of moduli it is convenient to have a
fixed cutoff $D$ and to normalize each row by $q/N$.
Write
\begin{equation}\label{eq:ED}
 E_D(q)=\max_{a\bmod q}^*\frac1M\sum_{m\sim M}\sup_I
             \abs{\frac qN\sum_{n\in I}
                   A(n)\Delta_{q,D}(mn;a)}^2.
\end{equation}
We now take $\cI=(N,2N]$ and assume \eqref{eq:db}.
Put $\ell_N=\log(2N)$. All powers in $\ell_N^{O_K(1)}$
below depend only on $K$.

\begin{prop}\label{prop:reduce}
Take $s\in\{2,3\}$ and an integer $b\ge1$. Suppose
$N_0=N/b$, $J_0=N_0/Q$ and $H=Q/M$ satisfy
\begin{equation}\label{eq:piece}
    b\le J_0^2,\qquad J_0^{C_s}\le Q,\qquad
                   1\le H\le J_0^s N^{-\eta}
\end{equation}
for fixed $\eta>0$.
For every $B>0$, there is $C=C(B,K)>0$ such that
\begin{equation}\label{eq:reduce}
      \frac1Q\sum_{q\sim Q}E_D(q)
         \ll_{B,K,\eta} \ell_N^{-B},
                  \qquad D=(\log N)^C .
\end{equation}
If \eqref{eq:sw} holds we may take $D=1$, allowing
dependence also on the constants there.
\end{prop}
\begin{proof}
Split $\cI$ into $b$ consecutive intervals
$\cI_1,\ldots,\cI_b$ of length $N_0$, each open on
the left. In \eqref{eq:ED} the normalized sum for
$D=J_0$ is
\[
  \frac1b\sum_{j=1}^b
            \frac q{N_0}\sum_{n\in I\cap\cI_j}
                       A(n)\Delta_{q,J_0}(mn;a).
\]
Its square in absolute value is at most the average
of the squared absolute values. We may choose the
interval and the class separately in the resulting
bound for each $j$. For Theorem~\ref{th:main} on
$\cI_j$ the local length is $N_0$ and the containing
dyad has parameter $N\le N_0J_0^2$. Since
$q/N_0\asymp 1/J_0$ and $\sup |A|\ls1$, this gives
a power saving for the mean of $E_{J_0}(q)$ by
\eqref{eq:piece}. All further character sums can be
taken on the entire interval or a subinterval of it.
In particular, no Siegel--Walfisz condition was needed
on the individual pieces at their own scale.

We have $J_0\ge N^{\eta/s}$. For $1\le D<J_0$ consider the set
$\mathcal X_q=\{\chi\bmod q:D<\cond(\chi)\le J_0\}$.
For each $\chi$ put
\[
                   S_q(\chi)=\sum_{n\in\cI}A(n)\chi(n).
\]
We first treat the correction over $\cI$ without a
cutoff on $n$. After the normalization in \eqref{eq:ED}
its coefficients as a function of $m$ are
$q\ov{\chi(a)}S_q(\chi)/(N\vp(q))$, each $\ls1$.
Thus Lemma~\ref{lem:short} bounds the mean square in
$m$, uniformly in $a$, by
\begin{equation}\label{eq:corr}
 \frac{q}{N^2\vp(q)}
          \sum_{\chi\in\mathcal X_q}|S_q(\chi)|^2
               +O_\eps(N^\eps J_0^6/M).
\end{equation}
Since $M\ge N/J_0^{s+3}$ and $J_0^{225}\le N$, the second term is
$O(N^{-1/2})$ for small enough $\eps$.

For the first term, let the primitive character inducing
$\chi$ be $\chi^*$ of conductor $l$. Expanding
$\ind_{(n,q/l)=1}$ by M\"obius inversion in $S_q(\chi)$
and using Cauchy with weights $1/d$ gives
\[
 |S_q(\chi)|^2\ll \ell_N\sum_{d\mid q/l} d
             \abs{\sum_{dn\in\cI}A(dn)\chi^*(n)}^2.
\]
We bounded $|\chi^*(d)|$ by one. For each fixed $d,l$
the number of possible $q$ is $O(Q/(dl))$, and each
primitive character induces just one character at such
a modulus. Use $q/\vp(q)\ll\ell_N$ and sum over a
dyadic interval $R<l\le2R$, $D\le R\le J_0$. Its
contribution to the mean over $q$ is
\begin{align}
 &\ll \frac{\ell_N^2}{R N^2}
       \sum_{d\le 2Q/R}\sum_{l\sim R}\sum_{\chi^*\bmod l}^{\rm prim}
              \abs{\sum_{dn\in\cI} A(dn)\chi^*(n)}^2\notag\\
 &\ll \frac{\ell_N^{O_K(1)}}{R N^2}
      \sum_{d\le 2Q/R}(R^2+N/d)(N/d)\tau(d)^{2K}
 \ll \ell_N^{O_K(1)}\left(\frac R N+\frac1R\right).
                                                        \label{eq:mls}
\end{align}
For the second line we used the multiplicative large
sieve for primitive characters \cite[Chapter~7]{IK} and
$\tau(dn)\le\tau(d)\tau(n)$. The elementary bounds for
the sums involving $\tau$ follow, for instance, from
$\tau(n)^j\le\tau_{2^j}(n)$ for integers $j\ge1$, where
$\tau_k$ counts ordered $k$-fold products. On a prime
power this follows by assigning to each of $j$ divisors
an initial segment of the exponent positions, and
counting positions with each of the $2^j$ membership
patterns. Summing $\tau_k$ up to $Y$ costs
$O_k(Y(\log(2Y))^{k-1})$ by counting products.

Summing \eqref{eq:mls} over $R$ and using
\eqref{eq:cut} for the correction costs only additional
logarithms, since all $A_h$ satisfy \eqref{eq:db}.
Taking $C$ sufficiently large proves \eqref{eq:reduce}.
The estimate holds for every larger fixed $C$, with
$N$ sufficiently large.

Finally suppose \eqref{eq:sw} holds. For conductors
$1<l\le D=(\log N)^C$ we estimate the correction directly,
uniformly in $I$. Indeed a character induced from
$\chi^*$ gives $\chi(n)=\chi^*(n)\ind_{(n,q)=1}$.
The normalized contribution of all these characters
is $\ll D^2\ell_N^{1-B'}\tau(q)^{K_1}$ for every fixed
$B'>0$. This time no twist is made. Square, average
over $q$ and choose $B'$ sufficiently large, using
the same divisor moments. This gives the assertion
with $D=1$.
\end{proof}

%% file: descent.tex
\section{Passing to every smaller modulus}\label{sec:descent}

Theorem~\ref{th:main} treats a dyadic interval of moduli.
For fixed $M,N$ we cannot apply it directly at all smaller
scales, since $J$ would become too large. Instead we
lift the discrepancy to a multiple of the modulus with
the same conductor cutoff.

\begin{lem}\label{lem:lift}
For positive integers $q,r$, a unit $a\bmod q$ and
any $D\ge1$ we have
\begin{equation}\label{eq:lift}
    \sum_{\substack{b\bmod qr,\ (b,qr)=1\\ b\equiv a\bmod q}}
         \Delta_{qr,D}(l;b)=
                       \ind_{(l,r)=1}\Delta_{q,D}(l;a).
\end{equation}
\end{lem}
\begin{proof}
The indicator terms agree and both sides vanish on
nonunits modulo $qr$. The reduction of unit groups is
surjective, with kernel of order $\vp(qr)/\vp(q)$.
Summing a character over the lifts gives zero unless
it is trivial on that kernel. Such characters are the
pullbacks from $q$, with their conductors unchanged.
The size of the kernel supplies exactly the change in
normalization. In particular we may have $(r,q)>1$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:bilinear}]
By \eqref{eq:range} we can choose $s=2$ or $3$ and
$\theta'>\theta$ such that
\[
      (s+1)\theta'<(s-1)\beta,\qquad
        C_s\beta+(C_s-s)\theta'<s/2.
\]
These two inequalities say precisely that we can choose
a real number $j$ with
\[
  \frac{\beta+\theta'}s <j<
         \min\left(\beta-\theta',\frac{1/2+\theta'}{C_s}\right).
\]
Set $Q_*=X^{1/2+\theta'}$ and
$b=\lceil X^{\beta-\theta'-j}\rceil$. For $Q=Q_*$ and
$Q=2Q_*$ we have
\[
   J_0=\frac{N}{bQ}\asymp X^j,\qquad
        H\asymp X^{\beta+\theta'},\qquad
        H/J_0^s\asymp X^{\beta+\theta'-sj}.
\]
Thus $J_0^{C_s}\le Q$ and $H/J_0^s\le N^{-\eta}$ for
some fixed $\eta>0$ and all large $X$. Since
$\beta-\theta'<sj\le3j$, we have $b\le J_0^2$ as well.
Hence Proposition~\ref{prop:reduce} applies to both
dyads. Choose one $D$ for both, equal
to one if \eqref{eq:sw} holds. For an arbitrarily large
fixed $B_1$ we have
\begin{equation}\label{eq:top}
       \sum_{Q_*<l\le4Q_*}E_D(l)\ll Q_*(\log X)^{-B_1}.
\end{equation}

Take $1/2\le Q'\le X^{1/2+\theta}$ and
$R=Q_*/Q'\ge X^{\theta'-\theta}$. For $q\sim Q'$ let
$a$ attain the maximum in \eqref{eq:ED}, and average
over primes $r\sim R$. We have $Q_*<qr\le4Q_*$.
By \eqref{eq:lift}, the part of the normalized sum
in \eqref{eq:ED} with $r\nmid mn$ is
\[
    \frac1r \sum_{\substack{b\bmod qr,\ (b,qr)=1\\b\equiv a\bmod q}}
            \frac{qr}{N}\sum_{n\in I} A(n)\Delta_{qr,D}(mn;b).
\]
There are at most $r$ summands. Cauchy, then the
supremum in $I$ and the mean over $m$, bound this
part in mean square by $E_D(qr)$.

For the remaining part, uniformly in $m$ we have
\[
       \frac qN\sum_{n\in\cI}|A(n)\Delta_{q,D}(mn;a)|\ls1 .
\]
This follows from \eqref{eq:db}, the $O(D^2)$
characters, and the bound $1+N/q$ for the number of
terms in one progression when $(m,q)=1$. Thus we
can bound one factor of the square by $N^\eps$ up to
a constant, and the other by the same absolute sum
restricted to $r\mid mn$. For fixed $m,n$ there are
$O_{\theta,\beta}(1)$ primes $r\sim R$ dividing $mn$
since $mn\le4X$ and we may choose $\theta'$ in terms
of $\theta,\beta$. Averaging over the primes in the
dyad gives
\[
   E_D(q)\ll
       \frac{\log(2R)}R\sum_{\substack{r\sim R\\r\ {\rm prime}}}
                          E_D(qr)+O_\eps(N^\eps/R).
\]
We used the prime number theorem for the size of this
set. The maximizing class $a$ was held fixed during
this average. Every product $qr$ has $O_{\theta,\beta}(1)$
representations for the same size reason. From
\eqref{eq:top} we obtain, uniformly in $Q'$,
\[
   \frac1{Q'}\sum_{q\sim Q'} E_D(q)
         \ll (\log X)^{1-B_1}+O_\eps(N^\eps/R) .
\]
Take $\eps$ small enough in terms of $\theta,\beta$.
For $q\sim Q'$, Cauchy in $m$ bounds the maximum of
the weighted sum in \eqref{eq:bilinear} by
\[
            \ll\frac{MN}q \ell_N^{K/2} E_D(q)^{1/2}.
\]
Apply Cauchy in $q$, sum over the $O(\log X)$ dyadic
intervals down to $1$, and take $B_1>2B+K+4$.
This proves the corollary.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:primes}]
For the prime indicator \eqref{eq:sw} follows from
the Siegel--Walfisz theorem
\cite[Corollary~5.29]{IK}, as explained after
Corollary~\ref{cor:bilinear}. In the corollary take
$D=1$ and $\xi_{q,a}(m)=1$. For large $X$ all primes
in $\cI$ exceed the moduli. Thus the inner discrepancy
is exactly the one in \eqref{eq:prime} for $(m,q)=1$,
and it vanishes otherwise.
\end{proof}

%% file: notes.tex
\subsect{The two restrictions near equal lengths}
In the example $\beta=1/299$, $\theta=1/900$,
the ratio for the full length at $Q=X^{1/2+\theta}$
is
\[
           H/J^2=X^{-1/89700}.
\]
Thus even at the upper end there is room to increase
$Q$ by a small fixed power of $X$ for the proof just given.
For $\beta=1/1800$ and $\theta=1/4000$ we have instead
\[
      H/J^2=X^{7/36000},\qquad H/J^3=X^{-1/9000}.
\]
The three-colour estimate gives a saving in this case.
Here also we used the full length, which satisfies
$J^{1472}\le Q$. For a case in which splitting helps,
take $\beta=1/250$ and $\theta=1/3000$. Then
$224\beta>1/2+225\theta$, so the full length fails
the restriction in \eqref{eq:sizes} for $s=2$.
But $224\beta+222\theta=0.97<1$, and the proof with
shorter intervals gives \eqref{eq:prime}.
The two restrictions on the lengths arise in different
places. The inequality $J^{C_s}\le Q$ pays for expanding
shifted products against the reciprocal phase.
The inequality $H<J^s$ is needed for a saving in
\eqref{eq:lower} or in passing from \eqref{eq:six}
to the sample, even if the comparison of sampled and
ordinary means could be made with zero error.
At $M=N=\sqrt X$ and $Q>\sqrt X$ the interval on the
long side can have at most one element of a class.
The local variance argument depends on having other
points in the progression, and does not address this
configuration.

\subsect{Acknowledgement}
I thank Runbo Li for suggesting that I study balanced
bilinear sums in a fixed residue class beyond the
square-root level, without restrictions on the
factorization of the modulus.

\subsect{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance
with the research, proofs, writing, literature searches,
code and internal reviews. The supplement
\texttt{Sampling.lean} checks selected finite identities
for the adjoints, the diagonal cancellation, the
mixed moment, the ranges of exponents and several scalar inequalities. It was
checked with Lean 4.35.0 and Mathlib at commit
\texttt{56a00585}. The script \texttt{sampling\_checks.py}
tests finite instances of the projections, variations,
directions, partitions, interval decompositions and lifting
identity with exact arithmetic.
Neither check establishes the analytic estimates.
The proofs are proposed arguments. No part is claimed
to have been verified and understood by a human.

%% file: references.tex
\clearpage
\begingroup
\fontsize{11pt}{14pt}\selectfont

\endgroup

%% file: sampling.bbl
\begin{thebibliography}{99}
\setlength{\itemsep}{6pt}
\interlinepenalty=10000
\setlength{\parsep}{0pt}
\setlength{\parskip}{0pt}
\raggedright

\bibitem{DM}
C.~Dartyge and G.~Martin, \emph{Exponential sums with reducible
polynomials}, Discrete Anal. (2019), Paper~15, 31~pp.
\doi{10.19086/da.10793}. Cited version \arp{1802.09090v2}.

\bibitem{EH}
P.~D.~T.~A.~Elliott and H.~Halberstam, \emph{A conjecture in prime
number theory}, Symposia Mathematica \textbf{4} (1970), 59--72.
\href{https://zbmath.org/0238.10030}{Zbl 0238.10030}.

\bibitem{FKMGowers}
\'E.~Fouvry, E.~Kowalski and Ph.~Michel,
\emph{An inverse theorem for Gowers norms of trace functions
over $\mathbb F_p$}, Math. Proc. Cambridge Philos. Soc.
\textbf{155} (2013), 277--295.
\doi{10.1017/S030500411300025X}. Cited version \arp{1211.3282v3}.

\bibitem{FRbalance}
\'E.~Fouvry and M.~Radziwi\l\l, \emph{Another application of Linnik
dispersion method}, Chebyshevskii Sb. \textbf{19} (2018), no.~3,
148--163. \doi{10.22405/2226-8383-2018-19-3-148-163}.
Theorem~1 is Theorem~1.1 in \arp{1812.00562v2}.

\bibitem{FRunbalanced}
\'E.~Fouvry and M.~Radziwi\l\l, \emph{Level of distribution of
unbalanced convolutions}, Ann. Sci. \'Ec. Norm. Sup\'er. (4)
\textbf{55} (2022), 537--568. \doi{10.24033/asens.2501}. Cited version
\arp{1811.08672v1}.

\bibitem{FKS}
J.~B.~Friedlander, P.~Kurlberg and I.~E.~Shparlinski,
\emph{Products in residue classes}, Math. Res. Lett. \textbf{15}
(2008), 1133--1147. \doi{10.4310/MRL.2008.v15.n6.a6}.
Cited version \arp{0708.1562v1}.

\bibitem{IK}
H.~Iwaniec and E.~Kowalski, \emph{Analytic Number Theory}, Amer. Math.
Soc. Colloq. Publ. \textbf{53}, 2004. \doi{10.1090/coll/053}.

\bibitem{LiMulti}
R.~Li, \emph{Primes in arithmetic progressions to large moduli
with multilinear weights}. \arp{2611.29075v2}. See also
\href{https://hexagonmath.org/2612.01824v1}{Hexagon 2612.01824v1}.

\bibitem{May}
J.~Maynard, \emph{Primes in arithmetic progressions to large moduli
III: Uniform residue classes}, Mem. Amer. Math. Soc. \textbf{306}
(2025), no. 1544. \doi{10.1090/memo/1544}. Cited version
\arp{2006.08250v1}.

\bibitem{MV}
H.~L.~Montgomery and R.~C.~Vaughan, \emph{The large sieve},
\emph{Mathematika} \textbf{20} (1973), 119--134.
\doi{10.1112/S0025579300004708}.

\bibitem{Pei}
Z.~Pei, \emph{Higher Gowers uniformity of the primes with
power savings}, \href{https://hexagonmath.org/2612.08435v1}{Hexagon 2612.08435v1}.

\bibitem{Pouly2026Fibres}
B.~Pouly, \emph{Short factors in convolutions over densely
divisible moduli}, Zenodo (2026). \doi{10.5281/zenodo.25557527}.

\bibitem{Pouly2026NumeratorsVtwo}
B.~Pouly, \emph{Kloosterman fractions with a free numerator and
convolutions in arbitrary residue classes}, version~2,
Zenodo (2026). \doi{10.5281/zenodo.25615716}.

\bibitem{Pouly2026Residues}
B.~Pouly, \emph{Products of two primes in every reduced class
for almost all moduli}, Zenodo (2026).
\doi{10.5281/zenodo.25660704}.

\bibitem{RakhmonovProducts}
F.~Z.~Rakhmonov, \emph{Uniform distribution of products of two
primes in arithmetic progressions and applications to binary
additive problems}. \arp{2612.33502v1}.

\bibitem{WrightII}
T.~Wright, \emph{Trilinear Kloosterman fractions II: subdyadic
intervals and nearly balanced convolutions}. \arp{2608.27732v1}.
\end{thebibliography}
